\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Derivatives and close neighbours of zeta a-points}
\newcommand{\TitleLines}{Derivatives and close neighbours of zeta $a$-points}
\newcommand{\ShortTitle}{Derivatives and close neighbours of zeta $a$-points}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\usepackage{tikz}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,d}
\newcommand{\area}{\,dA}
\newcommand{\cD}{\mathcal D}

\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}

\newcommand{\cR}{\mathcal R}

\newcommand{\disk}{\mathbb D}
\newcommand{\Et}{\EE_t}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\lpos}{\log^+}

\begin{document}
\frontmatterRMF
\begin{abstract}
Choose a solution of $\zeta(z)=a$ in a vertical strip to the
right of the critical line, with $a\ne0$ fixed. How often is
there another solution within distance $h$? In a height interval
$(Y,2Y]$, for a strip with left edge $1/2<s<1$, we find
that the fraction is asymptotic to a positive constant
times $h^4$ as $h\to0$ with
$h^2(\log Y)^s\sqrt{\log\log Y}\to\infty$.
Conditional on this event, with probability tending to one
there is a unique critical point in the disc, at distance
$o(h)$ from the midpoint.

We obtain a law for any fixed number of neighbours.
It gives a random polynomial for the rescaled function
around the chosen solution. The density of the other roots
in the unit disc is proportional to the squared Vandermonde
with the origin included. For the number of neighbours
we give an expansion in even powers of $h$ to every fixed
order, with a separate error for the comparison in height.
The first correction depends only on the two edges of
the strip. We also bound the number of points
of multiplicity at least $m\ge2$ by
$O_m(Y(\log Y)^{-2s(m-1)}/\log\log Y)$, uniformly in $a$.

The count per unit height differs from the prediction of the
random Euler product by $O((\log Y)^{-s})$, uniformly in $a$,
even with a convex restriction on $\zeta'(z)$ in a bounded
range of real parts. For a half-strip we prove this estimate
for discs and show why uniformity for general convex sets
fails near $a=1$. We give results in shorter intervals
and for partial sums of powers of zeta with arbitrary
completely multiplicative phases.
\end{abstract}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\small\linespread{.98}\selectfont
\tableofcontents
\endgroup
\newpage
\section{Two solutions of the same equation}\label{sec:pairs}

Consider the solutions of
\[
                  \zeta(z)=2,\qquad
       \tfrac34\le\Re z\le\tfrac78,\quad Y<\Im z\le 2Y .
\]
There are asymptotically $cY$ of them, with $c>0$. Mark one
uniformly, and draw a disc of small radius $h$ about it.
What is the probability that the disc contains a second
solution of $\zeta(z)=2$? Only the marked solution must lie in
the rectangle. We count with multiplicity throughout.
In particular, at a double point there is already a second
solution at distance zero.

There are two small quantities here. One is the chance of
seeing a pair. The other is the error in replacing vertical
averages by a probability distribution. We will see a law
for pairs even when the error in the count of individual
points exceeds the number of pairs. For example, take
\[
                 h=(\log Y)^{-3/8}.
\]
The probability in question is asymptotic to
$c_2(\log Y)^{-3/2}$ for a constant $c_2>0$. The probability
of a multiple point is smaller by at least a factor of
order $\log\log Y$. Conditional on seeing another solution,
the probability that it is within $h/2$ tends to $1/16$.

\begin{thm}[Close pairs]\label{thm:pair}
Fix $1/2<s<1$, $b>0$ and $a\in\C\setminus\{0\}$. Mark a
solution $z$ of $\zeta(z)=a$ uniformly among the solutions in
\[
             s\le\Re z\le s+b,\qquad Y<\Im z\le 2Y .
\]
Suppose $Y\to\infty$, $h\to0$ and
\begin{equation}\label{eq:hp}
              h^2(\log Y)^s\sqrt{\log\log Y}\to\infty .
\end{equation}
The probability of a second solution within distance $h$ is
asymptotic to $c_2 h^4$, with $c_2=c_2(s,b,a)>0$ given in
\eqref{eq:constant}. Conditional on this event, the following
hold with probability tending to one.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The disc contains just two solutions $z,z_1$, both simple.
\item It contains just one zero of $\zeta'$, simple, at
distance $o(h)$ from $(z+z_1)/2$.
\end{enumerate}
The conditional law of $(z_1-z)/h$ tends to the measure with
density $2|u|^2/\pi$ on the unit disc with respect to planar
area. The displacement may be set to zero when \textup{(i)}
fails.
\end{thm}

The first derivative plays two roles. A small derivative at
a solution makes a close neighbour plausible. Yet solutions
are sampled more heavily where the derivative is large.
To see the two effects in one calculation, start with
$Q(v)=Bv+Cv^2$, $C\ne0$. Its second zero is $-B/C$.
A uniform planar density for $B$ near zero would give a
probability of order $h^2$ for $|B|\le h|C|$. If one finds
the initial zero by varying a constant term, the change
from position to constant term has real Jacobian $|B|^2$.
This gives
\begin{equation}\label{eq:pairtoy}
                 \int_{|B|\le h|C|}|B|^2\area(B)
                         =\frac{\pi}{2}h^4|C|^4 .
\end{equation}
The derivative of the quadratic vanishes at the midpoint.
Both features survive for zeta. What needs proof is the
local density for the coefficients at a precision that
shrinks with $Y$, including control of very small $C$.

\section{Counting with restrictions on the derivatives}
\label{sec:counts}

\subsection{Functions and intervals}
Fix
\[
        \tfrac12<s<1,\qquad 0<b\le\infty,\qquad
        L=\log Y,\quad R=\log L,\quad r=L^{-s}.
\]
All limits are as $Y\to\infty$ unless specified otherwise.
The notation for the logarithms refers throughout to the
length of the interval. For a holomorphic function $F$ write
\[
 \cR=\{s\le\Re z\le s+b,\ U<\Im z\le U+Y\},\qquad
 N(a)=\#\{z\in\cR:F(z)=a\}.
\]
The right edge is absent if $b=\infty$. A solution of
multiplicity $j$ gives $j$ indices. We use the same convention
for all counts. An $a$-point means a solution of $F(z)=a$.

We allow the following choices of $F$.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item\label{case:zeta} $F=\zeta$, $U\to\infty$ and $Y\le U$,
in any of the settings below. Here $\epsilon>0$ is fixed.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every interval with $Y\ge U^{2\nu(1-s)+\epsilon}$,
where $\nu=1273/4053$.
\item Assuming the Lindel\"of hypothesis, every interval with
$Y\ge U^\epsilon$.
\item Assuming the Riemann hypothesis, every interval with
$Y\ge(\log U)^A$, for fixed $A>4(1-s)/(2s-1)$.
\item Unconditionally, let $H\to\infty$ and let
$Y_0=Y_0(H)\to\infty$, $Y_0\le H$. The results hold
simultaneously for $Y_0\le Y\le H$ and all $U\in[H,2H]$
outside a set of measure $O(HY_0^{-c})$ for some $c=c(s)>0$.
The set is independent of the targets and tests.
\end{enumerate}
\item\label{case:section} Fix $\alpha>0$ and let $d_\alpha$
be given by $\zeta(z)^\alpha=\sum d_\alpha(n)n^{-z}$ for
$\Re z>1$, with the branch positive on the real axis.
Take
\begin{equation}\label{eq:polynomial}
 F(z)=P_{X,f}(z)=\sum_{n\le X}d_\alpha(n)f(n)n^{-z},
 \qquad Y^\epsilon\le X\le Y^{1/(2(1-s))-\epsilon}.
\end{equation}
Here $\epsilon>0$ is fixed, $U$ is arbitrary in $\R$ and $f$
is any completely multiplicative function with $|f(n)|=1$.
\end{enumerate}
In \ref{case:zeta} use $\alpha=1$. For $U=Y$ and, more generally,
$Y\ge U^{2(1-s)+\epsilon}$ we give an elementary proof of
the needed approximation. The stronger ranges in
\ref{case:zeta} use a mean square comparison specified
in Section~\ref{sec:reduction}.

\subsection{The comparison law}
Let $X_p$ be independent uniform variables on the unit circle,
indexed by the primes. Extend them completely multiplicatively.
On $\Re z>1/2$ put
\begin{equation}\label{eq:random}
   g(z)=\alpha\sum_p\sum_{j\ge1}\frac{X_p^j}{j p^{jz}},
   \qquad G(z)=\e^{g(z)}=\prod_p (1-X_p p^{-z})^{-\alpha}.
\end{equation}
We use the almost surely holomorphic version. Vertical
translation preserves the law. Let $\cD_b(a)$ be the expected
number of $a$-points of $G$ on
$s\le\Re z\le s+b$, $0<\Im z\le1$.

For $k\ge1$ write $N(a,E)$ and $\cD_b(a,E)$ for the same
counts as $N(a)$ and $\cD_b(a)$ with the additional
restriction
\begin{equation}\label{eq:mark}
                   (F'(z),\ldots,F^{(k)}(z))\in E\subset\C^k
\end{equation}
and its counterpart for $G$. We call the vector in
\eqref{eq:mark} the mark. For $a\ne0$ either count may
instead use the derivatives of the local logarithm, with
the same choice on both sides of a comparison.

A polynomial test of complexity $D$ is a Boolean combination
of at most $D$ sign conditions on real polynomials of degree
at most $D$ in the real and imaginary coordinates. There
is no bound on the coefficients. We include equalities and
both strict and weak inequalities.

\begin{thm}[Count and marks]\label{thm:count}
Uniformly for $a\in\C$,
\begin{equation}\label{eq:count}
                  N(a)/Y=\cD_b(a)+O(r).
\end{equation}
For $k\ge1$, uniformly in $a$ and over polynomial tests of
fixed complexity,
\begin{equation}\label{eq:marks}
        N(a,E)/Y=\cD_b(a,E)+O_k(r R^{k-1}).
\end{equation}
If $b<\infty$, \eqref{eq:marks} also holds uniformly over
all Borel convex sets $E\subset\C^k$.
\end{thm}

Implicit constants may depend on the fixed strip and
parameters of \ref{case:zeta} or \ref{case:section}, and on
fixed orders and complexity bounds. They are independent
of the origin, of $X,f$ in \eqref{eq:polynomial}, and of
the coefficients defining the tests. For example, one may
restrict $\zeta'$ to any disc, with centre and radius
chosen after observing the points. The conclusions of
Theorem~\ref{thm:count} also hold with either convention
on each edge. We will count every possible boundary
hit in the error bound.

The distinction between a strip and a half-strip is
necessary even for $k=1$. As $a\to1$ a family of simple
points goes to the right. Their derivatives are concentrated
near a circle much smaller than its distance to zero.

\begin{thm}[Convex sets in a half-strip]\label{thm:convex}
Let $b=\infty$, $k=1$ and use $F'$ as mark.
For each fixed Borel convex set $E\subset\C$,
\begin{equation}\label{eq:conv}
       \sup_{a\in\C}|N(a,E)/Y-\cD_\infty(a,E)|\to0.
\end{equation}
Already for $\zeta$ and $U=Y$, the following occur.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There exist $a=a(Y)\to1$ and compact convex sets
$E=E(Y)$ for which the difference without absolute values
tends to $\log 2/(2\pi)$.
\item For every function $\epsilon(Y)>0$ tending to zero
there is one fixed compact convex set $E$ with nonempty
interior for which the left side of \eqref{eq:conv} divided
by $\epsilon(Y)$ is unbounded.
\end{enumerate}
\end{thm}

For \eqref{eq:count} it is important to use the current
target. The limit of $\cD_\infty(a)$ as $a\to1$, $a\ne1$,
exceeds $\cD_\infty(1)$ by $\log 2/(2\pi)$. No such
extra term will occur in counts of close neighbours.

\section{Several neighbours and the function seen from a solution}
\label{sec:clusters}

\subsection{The count at each radius}
Fix $m\ge2$ and let $0\le h\le h_0$, where
$0<h_0<(s-1/2)/4$ is sufficiently small in terms of the
fixed parameters of the interval estimates. Write
\[
 N_m(h,a)=\#\{z\in\cR:F(z)=a,\ 
                   \#\{v:|v-z|\le h,\ F(v)=a\}\ge m\}.
\]
Only the starting point is restricted to $\cR$. We count
each of its indices once if the inner test is met. Set
\[
                  d_j=j(j+1)-2,\qquad j\ge1,
\]
with $h^{d_1}=1$ even at zero. In the random case let
$\cD_{b,m}(h,a)$ denote the expected count in unit height.

For real $\sigma\ge s$ denote by $p_{\sigma,m}$ the density
with respect to planar area in each coordinate of
\[
     \big(g(\sigma),g'(\sigma),g''(\sigma)/2!,\ldots,
                                      g^{(m)}(\sigma)/m!\big).
\]
The continuous version will be constructed in
Section~\ref{sec:density}. Let $\cL_a=\{\lambda:\e^\lambda=a\}$,
empty at $a=0$. For $m\ge1$ define
\begin{align}
   q_m(\sigma,a,v)&=|v|^{2m}
      \sum_{\lambda\in\cL_a}p_{\sigma,m}
              (\lambda,\underbrace{0,\ldots,0}_{m-1},v),
                                                     \label{eq:q}\\
   M_m(a)&=\int_s^{s+b}\int_\C q_m(\sigma,a,v)\area(v)\dd\sigma .
                                                     \label{eq:M}
\end{align}
The dependence on the strip and on $\alpha$ is suppressed.

The error in the local law will have three sources.
For $0<h\le h_0$ put
\begin{equation}\label{eq:error}
 \mathcal E_m(h)=
     h^{d_m+1}
     +\frac{r h^{d_m-m}}{R}
     +\frac1R\sum_{j=1}^{m-1}r^{2(m-j)}h^{d_j}.
\end{equation}
The first term is the Taylor error. The second measures
the resolution in the value, integrated over real parts.
The sum allows for the region where at least one required
Taylor coefficient is below our resolution. For the
random product put $\mathcal E_m^*(h)=h^{d_m+1}$.

\begin{thm}[Frequency of close neighbours]\label{thm:many}
Uniformly over the whole plane,
\begin{equation}\label{eq:upper}
       \frac{N_m(h,a)}Y\ll_m
       h^{d_m}+\frac1R\sum_{j=1}^{m-1}r^{2(m-j)}h^{d_j}.
\end{equation}
For $0<h\le h_0$, uniformly in $a$,
\begin{equation}\label{eq:asymp}
       \frac{N_m(h,a)}Y
       = h^{d_m}\frac{\pi^{m-1}}{m!}M_m(a)
                                      +O_m(\mathcal E_m(h)).
\end{equation}
This also holds for $\cD_{b,m}(h,a)$ in place of
$N_m(h,a)/Y$, with $\mathcal E_m^*$ in place of
$\mathcal E_m$. One has $\cD_{b,m}(h,a)\ll_m h^{d_m}$
even at $h=0$.

One has $M_1(a)=\cD_b(a)$. For each fixed $j$, $M_j$ is bounded,
positive for $a\ne0$, and continuous except for the stated
jump for $j=1$, $b=\infty$. In particular \eqref{eq:asymp}
gives a relative asymptotic on every compact annulus
$0<r_0\le |a|\le r_1<\infty$ when $h\to0$ and
\begin{equation}\label{eq:res}
                     h^m\sqrt R/r\to\infty .
\end{equation}
\end{thm}

Thus the constant for Theorem~\ref{thm:pair} is
\begin{equation}\label{eq:constant}
                       c_2=\frac{\pi M_2(a)}{2M_1(a)} .
\end{equation}
At $h=0$, \eqref{eq:upper} bounds the number of points of
multiplicity at least $m$ by $O_m(Yr^{2(m-1)}/R)$. For
$m=2,3$ the upper bounds per unit height are respectively
\[
           O(h^4+r^2/R),\qquad
           O(h^{10}+(r^2 h^4+r^4)/R).
\]
For pairs the error in \eqref{eq:asymp} is
$O(h^5+(r h^2+r^2)/R)$. In the opening example, at
$h=(\log Y)^{-3/8}$ it gives a relative error
$O(1/\log\log Y)$. For fixed nonzero $a$, almost all
the $a$-points in the strip are simple. This assertion uses $s>1/2$ fixed.

\subsection{The limiting polynomial}
We can record the function itself on the scale of an
unusually close group. Choose one of the $N_m(h,a)$ indices
uniformly, with position $z$, and put
\begin{equation}\label{eq:rescale}
       B_{z,h}(Z)=\frac{F(z+hZ)-a}{a h^m}.
\end{equation}
For the random product the sampling convention is to sum
a test over the eligible indices in unit height, take
expectation and divide by the expected count.

\begin{thm}[Local law]\label{thm:local}
Let $a$ lie in a compact annulus and assume \eqref{eq:res}
with $h\to0$. With probability tending to one the disc
contains exactly $m$ indices with distinct positions. In
general, sample $m-1$ of the other indices uniformly
without replacement in order, and write
$U_{1,h},\ldots,U_{m-1,h}$ for their displacements divided
by $h$. Put $V_h=F^{(m)}(z)/(m!a)$. The joint law of
\[
       \big(\Re z,U_{1,h},\ldots,U_{m-1,h},V_h, B_{z,h}\big)
\]
is asymptotic to that of
\begin{equation}\label{eq:polylaw}
        \left(\Sigma,U_1,\ldots,U_{m-1},V,
                              V Z\prod_{j=1}^{m-1}(Z-U_j)\right).
\end{equation}
Here $(\Sigma,V)$ has density $q_m(\sigma,a,v)/M_m(a)$
on $[s,s+b]\times\C$ with respect to $\dd\sigma\area(v)$.
Independently, the $U_j$ have joint density
\begin{equation}\label{eq:detlaw}
 \frac{m!}{(m-1)!\pi^{m-1}}
   \left|\det(u_i^j)_{1\le i,j\le m-1}\right|^2
                      \qquad (u_i\in\disk)
\end{equation}
with respect to product area, where $\disk$ is the unit disc.
The same conclusions hold for $G$ as $h\to0$, $h>0$.

The assertion about laws means convergence of the difference
of the integrals of each bounded continuous test, uniformly
in the annulus. The function in the test is restricted to
any fixed closed disc, with the uniform norm.
\end{thm}

In particular, up to order the squared radii of the limiting
neighbours are independent with densities $(j+1)t^j$,
$0<t<1$, $1\le j\le m-1$. The largest has distribution
function $t^{d_m/2}$. The law includes the critical points
of the rescaled function and the response to replacing $a$
by $a(1+h^m v)$ with $v$ fixed. We give the details in
Section~\ref{sec:critical}.

\subsection{Quantitative tests}
Write $U_h=(U_{1,h},\ldots,U_{m-1,h})$.
On the product of $\R\times\C^{m-1}\times\C$ and the
space of continuous complex functions on a fixed disc
$|Z|\le C$, use the sum of the Euclidean and uniform
distances.
Take a test
\begin{equation}\label{eq:test}
 \Psi(x,u,v,B)=\one_E(x,u,v)\,\psi(x,u,v,B)
\end{equation}
where $E\subset\R\times\C^{m-1}\times\C$ is Borel convex
or a polynomial test of fixed complexity, and $\psi$ is
bounded by one with Lipschitz constant at most one.
Write $N_m(h,a;\Psi)$ for the sum over eligible starts
of $\Psi(\Re z,U_h,V_h,B_{z,h})$, averaging over the random
choice of neighbours.
For $a=0$ take $V_h$ and $B_{z,h}$ zero. For fixed $C$
take $h$ small enough for the required discs to be
in the domain of holomorphy. In particular for $G$ we
need $Ch<s-1/2$.

\begin{thm}[Tested counts]\label{thm:tested}
Uniformly in $a$ and the tests \eqref{eq:test},
\begin{align}
 \frac{N_m(h,a;\Psi)}Y
   &=\frac{h^{d_m}}{(m-1)!}
     \int_s^{s+b}\int_\C\int_{\disk^{m-1}}
       \Psi\left(\sigma,u,v,vZ\prod_{i=1}^{m-1}(Z-u_i)\right)
                                                    \notag\\[-2pt]
   &\hspace{22mm}{}\cdot
       |\det(u_i^j)_{1\le i,j<m}|^2\,
       q_m(\sigma,a,v)\prod_{i=1}^{m-1}\area(u_i)
                    \area(v)\dd\sigma+O(\mathcal E_m(h)).
                                                  \label{eq:tested}
\end{align}
The number per unit height of eligible starts whose disc
does not contain exactly $m$ indices at distinct positions
is $O(\mathcal E_m(h))$. The same assertions hold for the
expected count in unit height for $G$ with error
$O(\mathcal E_m^*(h))$. Constants may depend on $C$ and
the complexity bound.
\end{thm}

Thus on a compact annulus the error for the conditional
law on these tests is $O(\mathcal E_m(h)/h^{d_m})$ under
\eqref{eq:res}. Only the free coordinates $x,u,v$ enter
the sharp restriction. For instance, the lower derivatives
of the limiting polynomial are exact functions of $u,v$.
An equality involving them can hold in the limit and
fail throughout the approximating sequence.

\subsection{Counting lists}
Alternatively, choose a starting index in $\cR$, and form
an ordered list of $m-1$ other indices within distance $h$
of it. Require all $m$ indices to be different but allow
coincident positions. Let $N_m^{\rm ord}$ be the number
of such lists including the choice of starting index.

\begin{cor}\label{cor:lists}
The bound \eqref{eq:upper} holds also for $N_m^{\rm ord}$.
In \eqref{eq:asymp} and \eqref{eq:tested} multiply the main
terms by $(m-1)!$, using a sum of the tests over the lists.
The bound for exceptional starts holds for the corresponding
lists. The local law is unchanged when sampling uniformly
over these lists and keeping the order. This includes the
analogous statements for $G$.

For lists in setting \ref{case:zeta}(iii) require
$A>A_m(s)$, where $\kappa=s-1/2$, $\lambda=1-s$ and
\begin{equation}\label{eq:listmoment}
 A_m(s)=\max\left\{2m\lambda,\
      \max_{\substack{1\le j\le\lfloor m/2\rfloor\\
                         j\le1+m\lambda}}
        \frac{2m\lambda+(j-1)(m-2j)}{m\kappa}\right\}.
\end{equation}
\end{cor}

The condition is only used to control cells with many
solutions. For $2\le m\le4$ it reduces to
$A>\max(2m\lambda,2\lambda/\kappa)$. For example,
at $s=3/4$ one can take the same $A>2$ for all three
orders. Section~\ref{sec:blocks} explains the choice
of moment in each block of primes.

\section{When two ways of counting first differ}\label{sec:surplus}

For pairs, the rule of counting one start with a neighbour
and the rule of counting ordered pairs have the same main
term. Their first difference is much smaller than the
error in \eqref{eq:asymp}. Indeed if a start has just one
neighbour the two counts agree exactly. With two neighbours
the start gives two ordered pairs instead of one, so we
should count triples to measure the difference.

\begin{cor}\label{cor:surplus}
On a compact annulus of targets, for $h\to0$ with
$h^3\sqrt R/r\to\infty$,
\begin{equation}\label{eq:surplus}
       \frac{N_2^{\rm ord}(h,a)-N_2(h,a)}Y
                        \sim\frac{\pi^2}{6}M_3(a)h^{10}.
\end{equation}
No extra restriction in \ref{case:zeta}(iii) is needed.
The same holds for the expected counts in unit height
for $G$ for every $h\to0$, $h>0$.
\end{cor}

More generally let $n_z$ be the number of \emph{other}
indices at distance at most $h$ from the starting index
at $z$. Put
\[
  T_\omega(h,a)=\sum_{\substack{z\in\cR\\ F(z)=a}}\omega(n_z),
        \qquad \Delta_+\omega(n)=\omega(n+1)-\omega(n)
\]
for a real-valued function $\omega$ on the nonnegative
integers.
Use $T_\omega^*(h,a)$ for the expected sum for $G$ in
unit height. Two parameters play different roles. The
number of points necessary for a nonzero contribution
controls the scale one must resolve. Growth of the weight
controls the moment needed in an exceptional cell.

\begin{thm}[Expansion of neighbour counts]\label{thm:expansion}
Fix integers $m\ge2$, $p\ge1$, $K\ge0$, and suppose
\begin{equation}\label{eq:weight}
   \omega(0)=\cdots=\omega(m-2)=0,\qquad
               |\omega(n)|\le(1+n)^{p-1}.
\end{equation}
In \ref{case:zeta}(iii) require $A>A_{\max(p,2)}(s)$
from \eqref{eq:listmoment}. There are bounded continuous
functions $b_{j,k}(a)$ for integers $j\ge2$, $k\ge0$,
given by \eqref{eq:even} below, with
\begin{equation}\label{eq:b0}
                b_{j,0}(a)=\frac{\pi^{j-1}}j M_j(a),
\end{equation}
such that uniformly in $a,\omega$ and $0<h\le h_0$,
\begin{align}
 \frac{T_\omega(h,a)}Y
    &=\sum_{\substack{j\ge m,\ k\ge0\\ d_j+2k\le d_m+2K}}
        \frac{\Delta_+^{\,j-1}\omega(0)}{(j-1)!}
                 b_{j,k}(a)h^{d_j+2k} \notag\\
    &\quad+O_{m,p,K}\left(h^{d_m+2K+2}
          +\frac{r h^{d_m-m}}R
          +\frac1R\sum_{j=1}^{m-1}r^{2(m-j)}h^{d_j}\right).
                                                  \label{eq:series}
\end{align}
For $T_\omega^*(h,a)$ in place of $T_\omega(h,a)/Y$,
only the error $O_{m,p,K}(h^{d_m+2K+2})$ is needed.
The coefficients depend on the fixed strip and $\alpha$.
Here $h_0$ may also depend on $p$ and the margin in
the height hypothesis.
\end{thm}

For $\omega(n)=\one_{n\ge m-1}$ take $p=1$. For
$\omega(n)=(m-1)!\binom n{m-1}$ take $p=m$. In the
second case only $j=m$ contributes and the coefficients
are those of the ordered count. For both rules the
first Taylor error improves from $h^{d_m+1}$ to
$h^{d_m+2}$ on taking $K=0$. The successive terms of
\eqref{eq:series} are informative in height only to the
extent that they exceed the two remaining errors.
For \eqref{eq:surplus} take the difference of the weights
at the outset. Its first possible contribution is at
$m=3$, with growth requiring only $p=2$.

The first correction can be expressed using only the
two edges. Put $I_m(x,a)=\int_\C q_m(x,a,v)\area(v)$,
so $M_m(a)$ is the integral of $I_m$ across the strip.

\begin{prop}[The first correction]\label{prop:slope}
For $m\ge2$ the coefficient for lists is
\begin{equation}\label{eq:b1}
    b_{m,1}(a)=\frac{\pi^{m-1}}{4m^2(m+1)}
             \big(\partial_x I_m(s+b,a)-\partial_x I_m(s,a)\big),
\end{equation}
taking the right-edge term to be zero for a half-strip.
For $N_m(h,a)/Y$ the coefficient of $h^{d_m+2}$
is $b_{m,1}(a)/(m-1)!$.
\end{prop}

For pairs, for example, the coefficient of $h^6$ is
$\pi/48$ times the difference of slopes. To see why
the interior disappears, it will help to observe the
group at its centre of mass.

The proof in Sections~\ref{sec:higher}--\ref{sec:weights}
uses higher Taylor coefficients. We compare weighted
counts directly to the random product. We then expand
in ordered counts \emph{only for that product}, where
all the needed moments are available. This order of
operations keeps the height hypothesis independent of
the depth $K$ of the expansion.

\section{How to look for a group}\label{sec:model}
We give the calculation that leads from
\eqref{eq:pairtoy} to the scale in \eqref{eq:res}.
For the moment take $F=\e^g$ on a disc, and suppose $g$
is bounded there. If $m$ solutions lie within $2h$ of the
centre, then for small $h$ they correspond to the same
$\lambda\in\cL_a$. Translate the centre to zero. Dividing
$g-\lambda$ by the product of the $m$ linear factors and
using the maximum principle shows that
\begin{equation}\label{eq:toy}
             g(0)-\lambda=O(h^m),\quad
             g'(0)=O(h^{m-1}),\quad\ldots,\quad
             g^{(m-1)}(0)=O(h).
\end{equation}
The constants depend on the bound and on the original disc.
For coefficients with a smooth joint density, these tests
cost in probability
\[
              h^{2m}h^{2(m-1)}\cdots h^2=h^{m(m+1)}.
\]
There are order $h^{-2}$ places to try per unit area.
This accounts for $d_m$. To see the constant, divide
$g(hZ)-\lambda$ by $h^m$. The first $m$ Taylor coefficients
are now bounded and the next one has not changed. We will
pass to a polynomial of degree $m$ under the rare event
and change from coefficients to roots. To get an error
bound even near a collision, we will interpolate the
Taylor remainder at all the roots. This adjusts the
polynomial by a controlled amount in the space of its
coefficients, where we can estimate probabilities.

There is a difficulty even for $m=2$. At $\sigma=s$ our
Fourier comparison resolves the value of $g$ down to widths
of order $r$. In \eqref{eq:toy} the first width is $h^2$,
which can be smaller. The resolution improves as the
abscissa increases, so the obstruction is limited to a
thin strip. Indeed, with $s_1=(s+1)/2$ put
\begin{equation}\label{eq:resolution}
                 r_\sigma=L^{-\min(\sigma,s_1)} .
\end{equation}
On a mesh of step $\max(h,r_\sigma)$ we obtain a bound per
unit area of order $\max(h^2,r_\sigma)^2$. In particular
\[
            \int_s^{s_1} r_\sigma^2\dd\sigma
                           \le\frac{r^2}{2R}.
\]
This is where the square root in \eqref{eq:hp} enters.
For higher orders we need comparable resolution in all the
derivatives to get the estimate at distance zero. At the
primes that limit the Fourier comparison, differentiating
$p^{-z}$ costs about $R=\log\log Y$. Applying
$\partial_z+R$ instead costs $|R-\log p|$. Keeping these
combinations together will remove the losses from derivatives.

Finally, in counting individual points we will use a
different consequence of the same Fourier comparison. Move
the target by a small amount in logarithmic coordinates,
and let the derivative test move as well. The count can
change only at the two boundaries, in position and in the
space of derivatives. Estimating these events on a grid
makes it possible to average the count by the area formula.
This avoids estimating the logarithm of the distance to a
target at a near hit.

\section{Relation to earlier work}\label{sec:prior}

\subsection{Value distribution and simple points}
For $\zeta$ in a fixed strip with $1/2<s<s+b<1$, the
positive density for fixed $a\ne0$ goes back to Borchsenius
and Jessen \cite{BorJes}. In the notation of
\cite[(1.2) and the formula following it]{LamLR}, it is the
difference of the derivatives of the mean logarithmic
potential at the two edges, divided by $2\pi$.
Lamzouri, Lester and Radziwi\l\l\
\cite[Theorems~1.1, 1.3 and 2.1]{LamLR} prove an error
$O((\log Y)^{-s})$ in rectangle discrepancy for $\log\zeta$
at $\sigma=s$ and obtain an error
$O((\log Y)^{-s/2}\log\log Y)$ in the count per unit height
of these $a$-points for $U=Y$. We get the first of these
orders for the count itself, uniformly in $a$, including
a restriction on the first derivative. Our comparison of
characteristic functions is related to theirs. Baluyot and
Gonek \cite[Theorem~1.3]{BalGon} study another discrepancy,
for multiples of the ordinates modulo one.

Gonek, Lester and Milinovich \cite[Theorem~4]{GonLesMil}
give a lower bound of order $Y$ for the number of simple
$a$-points in a fixed open strip inside $1/2<\Re z<1$
up to height $Y$. For simultaneous occurrences of several
prescribed values of $\zeta$ and its derivatives in translated
discs of fixed radii, see Nagoshi
\cite[Theorem~9 and Corollary~1]{Nagoshi}. Theorem~2 of
\cite{NagoshiFam} concerns a family of Dirichlet characters.
For fixed $a\ne0$ the qualitative question of simplicity
can also be approached by convergence of translates once
one controls the local counts and rules out multiple
points of the limit. We estimate the exceptional set
uniformly in the value and measure the frequency and
positions of neighbours as their allowed distance tends
to zero. The derivative in \eqref{eq:mark} is observed at the solution itself.

\subsection{Sections and height}
The location and number of $a$-points of ordinary partial
sums are studied by Roy and Wainaina \cite{RoyWai}.
For a different approximation containing also a sum
multiplied by the factor in the functional equation, see
Crim, Frendreiss and Roy \cite[Theorem~3.1]{CrimFR} on
concentration near the critical line for $a\ne1$, and Roy
and You \cite[Theorem~1.2]{RoyYou} on the zero limiting
proportion on that line for $a\ne0$.

For \eqref{eq:polynomial}, convergence to the random
density with absolute error $o(1)$, and the threshold for
that convergence, appear in \cite[Theorems~1.1 and 1.2]{PoulyMax}.
The restriction on $X$ here leaves room for a power saving
in the first truncation. Theorems~3.4 and 3.5 of
\cite{PoulyMax} treat $\zeta$ itself for targets tending
to zero or infinity, giving relative errors and the
positions of typical neighbours there. The relative
precision of those results is essential for such targets.
Our estimates for close groups are uniform on the absolute
scale in \eqref{eq:asymp}. Their relative form concerns
targets in a fixed annulus. Sections~\ref{sec:reduction} and~\ref{sec:blocks}
give the mean square approximations of
\cite[Sections~36--37]{PoulyMax} and the additional
moments for lists. Alp\"oge \cite{AlpogeRH} has announced
a proof of the Riemann hypothesis with Claude. We state
the precise inputs separately. Case~\ref{case:zeta}(ii) uses the growth
bound on the critical line, and case~\ref{case:zeta}(iii)
uses the absence of zeros to its right. Neither input is
needed for cases~\ref{case:zeta}(i) and~\ref{case:zeta}(iv).

\subsection{Repulsion}
In the Gaussian setting, Nazarov and Sodin
\cite[Theorem~1.1]{NazSod} bound the $m$-point correlation
function of the zeros of a $2m$-nondegenerate Gaussian
analytic function on a compact set above and below by
constant multiples of the squared Vandermonde. Integrating
in the $m-1$ relative positions gives the exponent
$m(m-1)+2(m-1)=d_m$. Feng and Yao
\cite[Theorems~1--3 and 5]{FengYao} give Poisson limits
for the smallest distances in Gaussian models and a
bound on correlations for holomorphic sections on a
Riemann surface. For sufficiently high powers of the
line bundle they also prove that the correlations
extend smoothly and vanish on the diagonal. The present
laws concern the frequency of close groups. They do not
give the distribution of the minimum distance in $\cR$.

For the use of simultaneous Taylor data to control moments
near collisions see, in particular, Ancona and Letendre
\cite[Theorems~1.1, 1.6, 1.11 and 8.2]{AnconaLet},
including the holomorphic case. Michelen and Yakir
\cite[Sections~1.4.4 and 3.2]{MichYak} use contour integrals
for divided differences to handle the degeneracy of the
vector of values at nearby points. For local counts
of zeros and critical points defined using a covariant
derivative of the Gaussian entire function see
\cite[Theorem~1.1]{HaimiOR}. Our critical points are zeros
of the ordinary derivative. The independence of the radii
in \eqref{eq:detlaw} is a case of
\cite[Theorem~26]{HKPV}, with monomials of degrees $1$
through $m-1$. We give the short calculation. The steps
specific to this problem include the transfer at shrinking
scales for a deterministic vertical interval and the
identification of the factor \eqref{eq:q} from prime phases.

\section{The approximation needed on a vertical interval}
\label{sec:reduction}

\subsection{Mean squares}
Write $\Et$ for normalized integration over $[U-10,U+Y+10]$.
We may use a fixed extension of any other bounded length by
the same arguments. Complex coordinates in a cell are
translated by $\ii t$. For compact sets $K,K'$ with $K$ in
the interior of $K'$, and any holomorphic $D$ on a neighbourhood
of $K'$, subaveraging gives
\begin{equation}\label{eq:sub}
        \sup_K |D|^p\le C_{K,K'}\int_{K'} |D|^p\area,\qquad p>0,
\end{equation}
with a constant independent of $p$. Fixed enlargements and
derivatives below always leave a margin in the half-plane
of approximation.

We use two elementary estimates. For any finite coefficients
$b_n$,
\begin{equation}\label{eq:mean}
             \Et\left|\sum b_n n^{-\ii t}\right|^2
                           \ll\sum (1+n/Y)|b_n|^2.
\end{equation}
Majorize the normalized interval by a translate of a
constant times a squared sinc function of width comparable
to $Y$, divided by $Y$. Its Fourier transform is bounded
and supported on $[-C/Y,C/Y]$. For each $n$ at most
$O(1+n/Y)$ integers $l$ have $|\log(n/l)|\le C/Y$. Use
$2|b_n b_l|\le |b_n|^2+|b_l|^2$. For independent prime
phases the same left side with $n^{-\ii t}$ replaced by
$X_n$ is exactly $\sum |b_n|^2$. Also, for every fixed
$\alpha>0$,
\begin{equation}\label{eq:div}
                    0<d_\alpha(n)\ll_{\alpha,\eta} n^\eta
                                      \quad(\eta>0).
\end{equation}
Indeed majorize by a positive integral power of $\zeta$.
At a prime power $p^j$ its coefficient is polynomial in
$j$ and at most $C^j$. Absorb the latter bound at large
primes and the former at the remaining ones.

Write $P_{N,1}$ for the ordinary zeta sum when $\alpha=1$.
For any parameters $\alpha,f$ put
\begin{equation}\label{eq:J}
    J_{N,t}(z)=\alpha\sum_{p^l\le N,\ l\ge1}
                         \frac{f(p)^l}{l p^{l(z+\ii t)}} .
\end{equation}
For $\zeta$ itself use $f=1$.

\subsection{Two possible inputs}
Fix a sufficiently small $\gamma>0$, $s-\gamma>1/2$.
In what follows $K$ can be any fixed compact rectangle in
$\Re z>s-\gamma$, including those needed to estimate the
number of solutions. Take $N=Y^\delta$ with $\delta>0$
fixed and sufficiently small. We shall use, for some $c>0$,
either
\begin{equation}\label{eq:direct}
      \Et\sup_{z\in K}|F(z+\ii t)-P_{N,f}(z+\ii t)|^2
                                                   \ll Y^{-c}
\end{equation}
or, with holomorphic logarithms,
\begin{equation}\label{eq:log}
      \Et\sup_{z\in K}|\log F(z+\ii t)-J_{N,t}(z)|^2
                                                   \ll Y^{-c}.
\end{equation}

In \ref{case:section} choose $\delta<\min(\epsilon,1/2)$.
By \eqref{eq:sub}--\eqref{eq:div} the left side of
\eqref{eq:direct} is
\begin{equation}\label{eq:trim}
    \ll_\eta N^{1-2(s-\gamma)+\eta}
              +Y^{-1}X^{2-2(s-\gamma)+\eta}.
\end{equation}
First choose $\gamma$ small and then $\eta$ small. This
proves \eqref{eq:direct} and also gives a bounded second
moment of the supremum of $F$ on $K$.

For $\zeta$ with $Y\ge U^{2(1-s)+\epsilon}$ take
$X=\lfloor U^{1+\eta_0}\rfloor$, $\eta_0>0$ small.
At $v=z+\ii t$, $\sigma=\Re v$, apply Euler--Maclaurin
summation through a fixed even order $2j$. The integral
term has size $O(X^{1-\sigma}/U)$, the endpoint terms
are $O_j(X^{-\sigma})$ and the remainder is
\[
          O_j\big(X^{1-\sigma}(C U/X)^{2j}\big),
\]
by the integral of the absolute value of the last derivative.
These bounds hold for bounded $\sigma$ in the indicated
half-plane and $|\Im v|\asymp U$. Taking $j$ sufficiently
large in terms of $\eta_0$ gives the approximation by
$P_{X,1}$ with a power saving. Now \eqref{eq:trim} applies
with $\eta_0,\gamma,\eta$ sufficiently small. This proves
the input for Theorem~\ref{thm:pair}.

\subsection{Shorter intervals}
We make explicit the estimates from
\cite[(36.1), (36.2) and Section~37]{PoulyMax}.
In (i), (ii) we use
\[
    \int_{U-Y/2}^{U+3Y/2}|\zeta(1/2+\ii u)|^2\dd u
       \ll Y^{1+\theta},\qquad
               0\le\theta<\frac{s-1/2}{1-s}.
\]
Indeed by Bourgain and Watt \cite[Theorem~3]{BouWatt}
the integral is $O_\eta((Y+U^{\nu+\eta})\log U)$, by
covering the range by intervals centred at $u\asymp U$
of radius $u^{\nu+\eta}$. Since
$(\nu+\eta)/(2\nu(1-s)+\epsilon)<1/(2(1-s))$
for $\eta$ small, the claim follows in (i). In (ii)
use $|\zeta(1/2+\ii u)|\ll_\eta u^\eta$ with $\eta$ small
enough.

Set $\sigma_0=1/2$, $D=\zeta$. Choose $\beta$ and then
$\gamma$ with
\[
       \theta<2\beta(s-\gamma-\sigma_0),
               \qquad 2\beta(1-s+\gamma)<1.
\]
Let $\psi$ be smooth on $[0,\infty)$, equal to 1 up to 1
and zero from 2 onwards. For $Q=Y^\beta$ and $v=z+\ii t$,
write the sum of the Dirichlet series of $D(v)$ with
weights $\psi(n/Q)$ as
\[
          \frac1{2\pi\ii}\int_{\Re u=2}
                     D(v+u)Q^u\widehat\psi(u)\dd u ,
\]
where $\widehat\psi$ is its Mellin transform. Shift the
contour to $\Re u=\sigma_0-\Re z$ up to $|\Im u|=U/4$.
Only the pole of the transform at zero is crossed, giving
$D(v)$. The transform decays rapidly by integration by
parts, so polynomial growth gives negligible horizontal
and truncation errors. In (i), (ii) the new integral has
$L^2(\Et)$ norm $O(Q^{\sigma_0-\Re z}Y^{\theta/2})$
up to negligible errors. Use the integral triangle
inequality with the displayed mean square for
$|\Im u|\le Y/3$, and use $Y\ge U^{c_0}$ for some fixed
$c_0>0$ in bounding the remaining tails. 
Trim the smooth sum to $n\le N$ with $\delta<\min(\beta,1/2)$.
The estimate \eqref{eq:trim} with $X=2Q$ applies to the
difference. Using \eqref{eq:sub} with a margin now gives
\eqref{eq:direct}. We treat (iii) separately in
Section~\ref{sec:blocks}.

\subsection{An exceptional set independent of the target}
For (iv) use the elementary long-interval proof on
$[H-20,3H+20]$, replacing the truncation by $W^\delta$
for $Y_0\le W\le H$. The additional error is bounded by
\eqref{eq:trim}, now with lower cutoff $W^\delta$, upper
cutoff $H^\delta$ and averaging length comparable to $H$.
This gives
\[
 \frac1H\int_{H-20}^{3H+20}\sup_{z\in K}
        |\zeta(z+\ii t)-P_{W^\delta,1}(z+\ii t)|^2\dd t
                   \ll W^{-c}
\]
with a common $c>0$ depending only on $s$. For
$W=2^i Y_0\le H$, $i\ge0$, integrate the same supremum
over $[U-10,U+\min(2W,H)+10]$ and divide by $W$.
The average over $H\le U\le 2H$ is $O(W^{-c})$ by
interchanging integrals. Discard a set of measure
$O(HW^{-c/2})$ to make this last normalized local integral
$O(W^{-c/2})$. It controls all $Y\in[W,\min(2W,H)]$.
The difference between the cutoffs $W^\delta$ and $Y^\delta$
has mean square on each such interval bounded by a negative
power of $W$ by \eqref{eq:trim}, since $\delta<1/2$.
Summing the exceptional measures proves (iv) for
\eqref{eq:direct}. All compact sets required below can be
included in a single rectangle chosen before the targets
or marks.

\section{Choosing a moment for each block of primes}
\label{sec:blocks}

In \ref{case:zeta}(iii) the available approximation is
for the logarithm. Its second moment will suffice for
counts of starting points. A list of $m$ indices,
however, can give a weight as large as the $m$-th
power of the local count. We prove the following input,
using the branch obtained from $\Re z>1$.

\begin{prop}\label{prop:moment}
Assume the Riemann hypothesis. Let $m\ge2$ and
$Y\ge(\log U)^A$ with $A>A_m(s)$ in \eqref{eq:listmoment}.
For $\gamma,\delta>0$ sufficiently small, $N=Y^\delta$
and $K$ as in Section~\ref{sec:reduction}, there exists
$c>0$ such that
\begin{equation}\label{eq:higher}
       \Et\sup_{z\in K}|\log\zeta(z+\ii t)-J_{N,t}(z)|^m
                                                    \ll Y^{-c}.
\end{equation}
In particular the case $m=2$ gives \eqref{eq:log} in
the entire range \ref{case:zeta}(iii).
\end{prop}

One could first take the $\lceil m/2\rceil$-th power of
the logarithm in the contour estimate. Its pointwise cost
on the shifted line would enter the squared error as
$(\log U)^{2\lceil m/2\rceil}$. Instead we divide the
logarithm into blocks and use different moments on them.
The threshold in \eqref{eq:listmoment} satisfies
$A_m(s)\le m\lambda/\kappa$, since
$j-1\le m\lambda$ implies
$2m\lambda+(j-1)(m-2j)\le m^2\lambda$ for the indicated
integers. Recall $\lambda=1-s$ and $\kappa=s-1/2$ in
this section.

\subsection{Two bounds on a block}
Write $b_*=1/A$. For $\epsilon_0>0$ fixed and small,
the Riemann hypothesis gives
\[
     |\log\zeta(\sigma+\ii u)|\ll_{\epsilon_0}\log U
                 \le Y^{b_*}\cdot O_{\epsilon_0}(1)
\]
for $\sigma\ge1/2+\epsilon_0$, $u\asymp U$. Indeed
apply Borel--Carath\'eodory on discs centred to the right
of one, with a fixed margin from the critical line,
using polynomial growth of $\zeta$ and absolute
convergence at the centre.

Use the smooth cutoff $\psi$ of Section~\ref{sec:reduction}.
Start with the sum for $\log\zeta$ cut at $Q$ by
$\psi(n/Q)$ where $Y^{C_0}\le Q\le2Y^{C_0}$ with
$C_0$ large and fixed. The same Mellin shift as before,
now to $\Re u=1/2+\epsilon_0-\Re z$, gives pointwise error
\[
               \ll Y^{b_*} Q^{-\kappa+\gamma+\epsilon_0}
                        + U^{-10}
\]
for $\Re z\ge s-\gamma$ on the fixed compact sets.
This is a power saving if $C_0$ is chosen large enough
in terms of $b_*,\kappa$ and $\gamma+\epsilon_0<\kappa/2$.
Here the shifted contour stays in the zero-free region at
heights comparable to $U$ and one can take arbitrarily
many integrations by parts since $Q\le2U^{C_0}$.

Choose $Q/N$ a power of two. The smooth sum is the smooth
sum at $N$ plus $O(\log Y)$ differences between successive
cutoffs. Denote such a block by $D_x$, with lower cutoff
$Y^x$, $\delta\le x\le C_0+1$. The difference of the two
Mellin transforms has no pole. Shifting as above, and also
using the absolute sum, gives, for any fixed small $\eta>0$,
\begin{equation}\label{eq:blockinf}
          \sup_{t,z}|D_x(z+\ii t)|
               \ll Y^{-\kappa x+\min(x/2,b_*)+\eta}.
\end{equation}
Here $t$ ranges over the averaging interval. We take the
margins $\gamma,\epsilon_0$ small enough in terms of
$\eta,C_0$. For any fixed integer $j\ge1$,
\begin{equation}\label{eq:blockeven}
        \Et\sup_K|D_x(z+\ii t)|^{2j}
           \ll Y^{-2j\kappa x+(jx-1)_++\eta},
            \qquad y_+=\max(y,0).
\end{equation}
Indeed the $j$-th power has indices $\asymp_j Y^{jx}$
and coefficients bounded in modulus by a constant times
$d_j(n)$. Use \eqref{eq:mean}, \eqref{eq:div} and a fixed
enlargement in \eqref{eq:sub}. The small loss also absorbs
the margin in the real part.

\subsection{Two consecutive orders suffice}
Put $k=m\kappa$, $d=\lfloor m/2\rfloor$, $e=\lceil m/2\rceil$
and $c_x=\min(x/2,b_*)$. The exponent for the $m$-th
moment of each block, apart from the arbitrarily small
loss, is at most the minimum of
\begin{equation}\label{eq:choice}
       F_j=-kx+(jx-1)_++(m-2j)c_x,\qquad 0\le j\le d,
\end{equation}
by \eqref{eq:blockinf}--\eqref{eq:blockeven}. We can
also use the exponent $-kx+\frac{m}{2e}(ex-1)_+$ by
H\"older's inequality.

For $x\le1/e$ this last exponent is negative. If $m$
is odd and $1/e\le x\le1/d$, then $F_d=-kx+c_x$.
This is negative if $k>1/2$. Otherwise the condition
in \eqref{eq:listmoment} at $j=1$ gives
\[
       b_*<\frac{k}{m-2k}\le\frac{k}{m-1}
                   \le\frac{2k}{m+1}\le kx
\]
since $m\ge3$.

For $x\ge1/d$ choose $j=\lceil1/x\rceil$, so
$(j-1)x\le1\le jx$. If $F_{j-1}<0$ we are done.
Otherwise
\[
                    kx\le(m+2-2j)c_x .
\]
Since $2c_x\le x$, this forces $j\le1+m\lambda$.
If $j\le k$, use $x\ge2c_x$ with its nonpositive
coefficient in
\[
      F_j=(j-k)x-1+(m-2j)c_x
                              \le(m-2k)b_*-1<0.
\]
Here $m-2k=2m\lambda$. If $j\ge k$, the upper bound
on $kx$ gives
\[
    kF_j\le [j(m+2-2j)-2k]b_*-k
           =[2m\lambda+(j-1)(m-2j)]b_*-k<0 .
\]
These are the two parts of \eqref{eq:listmoment}.

The minimum of the available exponents is continuous and
strictly negative on the compact interval
$[\delta,C_0+1]$. Choose $\eta$ and the margins accordingly.
The triangle inequality in $L^m$ now gives a power
saving after summation. Finally replace the smooth cutoff
at $N$ by a sharp one, using \eqref{eq:blockeven} at
$j=e$, $x=\delta<1/e$. The same proof applies to this
difference since only the size and support of the
coefficients enter the even moment. This proves
Proposition~\ref{prop:moment}.

\section{Cells with a short logarithm}\label{sec:approx}
For now work in a bounded range $s\le\Re z\le B$, with $B>s$
fixed. For a cell of heights $[t,t+1]$ we include a fixed
neighbourhood of the rectangle
\[
                 [s,B]+\ii[0,1]
\]
in the translated coordinates. Take $h_0$ less than
$\gamma/10$ and small enough that the neighbourhood extends
at least $3h_0$ on each side. We enlarge when taking fixed
derivatives. To count neighbours on a fixed larger multiple
of the scale $h$ we will work with $h\to0$.

\subsection{Counting on the entire cell}
Let $K_t(a)$ count the solutions on this closed neighbourhood
after translation by $\ii t$. There is a fixed larger compact
rectangle $K$ as in Section~\ref{sec:reduction} for which
\begin{equation}\label{eq:jens}
       \sup_a K_t(a)\ll 1+\lpos\sup_{z\in K}|F(z+\ii t)|,
       \qquad \lpos x=\max(0,\log x).
\end{equation}
To see this, choose a large real $b_0$ and the two centres
$b_0,b_0+1$. About each take two concentric discs inside
$\Re z>s-\gamma$, the smaller covering the neighbourhood.
Such discs exist because the leftmost coordinate of the
neighbourhood is strictly larger than $s-\gamma$.
The term of index 2 separates the two values of $F$ at
the translated centres by at least $c 2^{-b_0}$, since
$\sum_{n\ge3}d_\alpha(n)n^{-b_0}\ll_\alpha 3^{-b_0}$.
Both values are bounded. Thus at one centre
$(F-a)/\max(1,|a|)$ is bounded away from zero. Jensen's
formula gives \eqref{eq:jens} with $K$ containing the larger
discs. This works also for $G$ by absolute convergence at
the centres.

The counts used here are measurable. On compact subsets
of a domain, local uniform convergence to a nonconstant
holomorphic function gives vague convergence of its
$a$-point measures, also for convergent targets. Use
small discs and Rouch\'e's theorem on a slightly larger
region with root-free boundary. In particular the count
on a fixed closed rectangle is upper semicontinuous.
In the supremum over targets one can restrict locally
to a compact disc by the bound on the function itself.
Integration of Borel tests against the counting measures
is measurable, including tests of derivatives and of
the translated function on compact discs. For ordered
choices of distinct indices one can integrate successively,
subtracting one unit mass at each selected position
before the next choice. This retains the other indices
at a multiple point.

\subsection{Short polynomials}
Given a large fixed $A_0$, write $P=L^{A_0}$, $J=J_{P,t}$.
On the torus use $J^*$, replacing $f(p)p^{-\ii t}$ by $X_p$.
A superscript star will denote the same replacement in any
polynomial of the phases and their conjugates. We give the
basic degree estimate for this comparison. If $D$ has
terms of the form
\[
      c_{mn} f(m)\overline{f(n)}(m/n)^{-\ii t},
                         \qquad 1\le m,n\le Y^{1/4},
\]
then
\begin{equation}\label{eq:basic}
             |\Et D-\EE D^*|\ll Y^{-3/4}\sum|c_{mn}|.
\end{equation}
Only the terms with $m=n$ contribute on the torus. For the
other terms integrate the exponential, using
$|\log(m/n)|\gg Y^{-1/4}$. The estimate holds for any
averaging interval of length comparable to $Y$.

On fixed compact sets as above there is a constant $c_0>0$
such that
\begin{equation}\label{eq:maxnorm}
 \left\|\sup_K|J|\right\|_{2n}+
 \left\|\sup_K|J^*|\right\|_{2n}
          \ll\sqrt n,\qquad 1\le n\le c_0 L/R .
\end{equation}
The first norm is in height and the second on the torus.
At an individual point the terms of prime exponent at least
two are absolutely bounded. For the linear prime sum on
the torus use
\begin{equation}\label{eq:multi}
          \EE\left|\sum_p c_p X_p\right|^{2n}
                          \le n!\left(\sum_p|c_p|^2\right)^n .
\end{equation}
Indeed, after the ordered list on one side is fixed, the
other side must be a permutation. In height one can apply
\eqref{eq:mean} to the $n$-th power, since $P^n<Y$
for small $c_0$. The same coefficient squares occur.
Now apply \eqref{eq:sub} with a fixed margin. This argument
also proves the bound for derivatives of any fixed order,
with an order-dependent constant, and for any subset of
primes.

The sum $g$ in \eqref{eq:random} converges almost surely
uniformly on compact subsets of $\Re z>1/2$. On a slightly
larger bounded open set the terms of prime exponent one
have summable expected squared area norms and mean zero.
Use convergence of the corresponding Hilbert space
martingale and \eqref{eq:sub}, then exhaust the half-plane.
The remaining terms converge absolutely. The estimate
\eqref{eq:maxnorm} holds for $g$ for all $n$ on the torus.

\subsection{What is discarded}
Fix any $B_1>0$ and a positive integer $q$. With input
\eqref{eq:log} require \eqref{eq:higher} at order
$\max(2,q)$. For the ordinary count and all tests
on one starting point take $q=1$, for lists take $q=m$.

\begin{lem}\label{lem:good}
For $A_0$ sufficiently large there is an event of good
cells, independent of $a$, on which there is a holomorphic
logarithm $g_t$ of $F(\,\cdot+\ii t)$ with
\begin{equation}\label{eq:good}
 \sup_K|g_t-J|\le L^{-B_1},\qquad
 \sup_K|J|\le R,\qquad \sup_a K_t(a)\ll W=1+\sup_K|J|.
\end{equation}
The estimates hold on fixed margins when derivatives
are used. On the complement,
\begin{equation}\label{eq:bad}
       \Et\left[\one_{\rm bad}
            \left(1+\sup_a K_t(a)^q\right)\right]\ll L^{-B_1}.
\end{equation}
The same assertions hold on the torus for $g,J^*$.
\end{lem}

\begin{proof}
Throughout the proof discard events of probability at most
$O(L^{-D})$ with $D$ arbitrarily large by choosing $A_0$ large
in terms of $D,B_1$ at the outset. For the bound on $\sup|J|$
use \eqref{eq:maxnorm} with $n$ a small multiple of $R^2$
and Markov's inequality.

With input \eqref{eq:direct} expand $\e^J$ up to degree
$k_0=\lceil C R\rceil$. On $\sup|J|\le R$ the error is
$O(L^{-B_1-4})$ for large fixed $C$. Take also
$k_0\ge\log P/\log 2$. The expansion has length at most
$P^{k_0}=\exp(O(R^2))<N$. Its Dirichlet coefficients agree
through $P$ with those of $P_{N,f}$ and have moduli bounded
by $d_\alpha(n)$ everywhere. Indeed the formal exponential
has nonnegative coefficients when the phases are removed.
The coefficient at $n\le P$ uses only prime powers up to
$P$ and at most $\log P/\log 2$ factors. By
\eqref{eq:sub}, \eqref{eq:mean} and \eqref{eq:div} the
squared norm of the supremum of the difference of the
two polynomials is $O(P^{-c})$ with $c>0$ independent of
$A_0$. Thus on the retained cells $F(\,\cdot+\ii t)$
differs from $\e^J$ by $O(L^{-B_1-3})$. Since
$|\e^J|\ge L^{-1}$ there, add the logarithm of the quotient
near one to $J$. This proves \eqref{eq:good} by
\eqref{eq:jens}. The latter estimate and the second
moment of the supremum of $F$ bound all fixed moments of
$\sup_a K_t(a)$. Hence \eqref{eq:bad} follows by
Cauchy--Schwarz.

For \eqref{eq:log} put $l=\max(2,q)$ and take
$\delta\lceil l/2\rceil<1$ in Section~\ref{sec:blocks}.
Trimming $J_{N,t}$ to $J$ costs $O(P^{-c})$ in the
$l$-th moment of the supremum. Indeed take the
$\lceil l/2\rceil$-th power of the difference. Its
coefficients vanish through $P$, are bounded by
$d_{\lceil l/2\rceil}$ and its length is less than $Y$.
Use \eqref{eq:sub}, \eqref{eq:mean} and H\"older's
inequality. Thus \eqref{eq:higher} gives
\[
       \Et\sup_K|\log\zeta(z+\ii t)-J(z)|^l\ll P^{-c}
\]
with $c>0$ independent of $A_0$. This gives
\eqref{eq:good}. On any discarded event of probability
$O(L^{-D})$ the integral of $\sup_K|J|^l$ with the
normalized measure is $O(L^{-D/2})$ by \eqref{eq:maxnorm}.
Together with \eqref{eq:jens} this proves \eqref{eq:bad}.
For $G$ just use \eqref{eq:maxnorm}
for $g$ and the squared norm of $g-J^*$, which is
$O(P^{-c})$ by orthogonality and \eqref{eq:sub}.
\end{proof}

We will pass between a count over $(U,U+Y]$ and the
integral of that count in translated cells of height one.
An interior starting point is seen for exactly a unit of
time. Points near the two ends cost $O_B(L^{-B})$ in the
normalized count for every fixed $B$. Indeed they can be
counted by integrating over end intervals of bounded
length, extending the integration past the ends. Apply
\eqref{eq:bad} with the appropriate $q$ and use
$O((1+R)^q)$ on good cells. The same argument works for
any test bounded by a fixed multiple of $1+\sup_a K_t(a)^q$,
and for starting windows of height $\le 2$ with a fixed
margin in the choice of the neighbourhood. Normalizing by
$Y+20$ instead of $Y$ has negligible effect. On the torus
one has stationarity and no end loss.

\section{Densities of Taylor coefficients}\label{sec:density}

We need a density estimate that survives weights depending
on the rest of the random function. We state it also for
large real parts, where a fixed block of primes gives a
less precise bound.

\begin{lem}\label{lem:block}
Fix $d\ge1$ and $\sigma_*>1/2$. At a point $z$ with
$\sigma=\Re z\ge\sigma_*$ take the first $d$ Taylor
coefficients, starting at order zero, of $g$ or of $J^*$
for $P$ sufficiently large.
There is a fixed finite set of primes whose contribution
has a continuous density supported in a fixed ball and
bounded by $C^{1+\sigma}$. This holds uniformly in the
truncation, and with unscaled derivatives in place of
Taylor coefficients.

For $\sigma$ in a fixed compact interval the full densities
are continuous in the point of evaluation and the vector
of coefficients. The densities and all their partial derivatives of any
fixed order in $\sigma$ and the real coordinates of
$x\in\C^d$ are bounded by $C_A(1+|x|)^{-A}$ for each
$A>0$, using $P$ sufficiently large for the given order. Those for $J^*$ tend locally
uniformly to those for $g$. For $1/2<\sigma\le1$ the
density for $g$ is everywhere positive.
\end{lem}

\begin{proof}
Take $8d$ primes, one in each interval
$lD\le\log p\le lD+1$, $1\le l\le8d$, with $D$ large
and fixed. These exist by Bertrand's postulate. The first
harmonic of a unit real projection of the vector from one
such prime has amplitude
\[
                  p^{-\sigma}|Q(\log p)|,
\]
where $Q$ is a complex polynomial of degree at most $d-1$
whose coefficient norm lies between two positive constants.
The angular variable has absorbed the height of $z$.
At most $d-1$ of the values of $|Q|$ can be below a
sufficiently small fixed constant. Indeed, interpolating
$Q(Dx)$ at any $d$ of the scaled nodes bounds its
coefficients by a fixed multiple of the maximum of the
values. Its coefficient norm is bounded below for $D\ge1$.

The remaining harmonics and their first two angular
derivatives are $O_d((1+\log p)^{d-1}p^{-2\sigma})$,
with fixed parameters understood. Thus, for each of at
least $7d+1$ primes the projection divided by its first
amplitude is close in $C^2$ to a translated cosine.
Its characteristic function at real frequency $\xi$
before division has modulus
\[
                 \ll (1+|\xi|p^{-\sigma})^{-1/2}.
\]
To verify this bound, use two arcs about the stationary
points on which the second derivative of the normalized
phase has constant sign and modulus bounded below. Where
its first derivative has modulus $\le u^{-1/2}$ the length
is $O(u^{-1/2})$ for $u=|\xi|$ times the amplitude, $u\ge1$.
On the rest of these arcs integrate by parts using monotonicity,
and on the complementary arcs use the lower bound for the
first derivative and the bounded second derivative.

Multiplying the bounds gives an integrable majorant
$C(1+c|\xi|p_{\max}^{-\sigma})^{-(7d+1)/2}$ in
$\R^{2d}$, with $p_{\max}$ the largest reserved prime.
It remains integrable after multiplication by $|\xi|$,
so the density of this block has bounded continuous
first derivatives on every compact range of $\sigma$.
Fourier inversion proves the assertion for the reserved
block, with the support bound following from absolute
convergence on this finite set. Independence gives the
full density by convolution. The remaining vector has
bounded moments of every fixed order by
\eqref{eq:maxnorm}. This gives the decay, since the
density of the reserved vector and its first derivatives
vanish outside a fixed ball. Continuity and convergence follow by dominated
Fourier inversion, using uniform convergence in mean
square of the series on compact sets with fixed
derivatives.

To see the full differentiability assertion, fix a
total order $l$. Use $l+1$ disjoint finite blocks, each
as above but with enough primes that its Fourier decay
on the compact range of $\sigma$ is
$O((1+|\xi|)^{-2d-2l-2})$. The interpolation argument
for the projections works for any fixed number of primes,
increasing $D$ as necessary. In differentiating the product
of these characteristic functions up to $l$ times in
$\sigma$, at least one block is left intact. The other
factors and their derivatives cost at most
$O((1+|\xi|)^l)$ in total, by absolute bounds on all
fixed derivatives of the finite blocks. Fourier inversion
thus gives joint derivatives through order $l$ of the
density of their sum, all supported in a common bounded
set. The remaining prime sum and its fixed derivatives
have bounded moments of all orders on a compact
enlargement. In the convolution formula take the
derivatives under expectation, using these moments.
Outside a large ball the remaining sum must have size
$\gg|x|$ for any term to contribute. This gives the
asserted rapid decay also for the derivatives. For
$J^*$ the required finite blocks can be included once
$P$ is sufficiently large.

For positivity it suffices that the remaining vector have
full support. Indeed the reserved density is positive on
some open set. Here is a finite-dimensional support
argument. Use a large cutoff $P_1$ beyond the reserved
primes. The linear terms of the remaining tail have the
form $x_p v_p$, $|x_p|=1$, with
\[
       \sum_{p>P_1}|v_p|^2<\infty,\qquad
       \sum_{p>P_1}|\ell(v_p)|=\infty
\]
for every nonzero complex linear functional $\ell$.
The second assertion follows from the polynomial in
$\log p$ and $\sum_p 1/p=\infty$ for $\sigma\le1$.
The sums of finitely many of the discs
$\{xv_p:|x|\le1\}$ are dense in $\C^d$. Otherwise real
convex separation gives a bounded support function in
some nonzero direction $\Re\ell$, a contradiction.

Fix the phases through $P_1$ outside the reserved set.
Approximate any required difference by such a finite
disc sum. Realize each disc coefficient as the mean of
a variable on the circle, independently, and use uniform
phases for all other tail primes. The mean squared
deviation of the linear part is at most
$\sum_{p>P_1}|v_p|^2$. The contribution of higher
harmonics tends uniformly to zero as $P_1$ increases.
Thus the desired open ball has positive probability after
these finite changes of distribution. This implies
positive probability under Haar measure as well. For
a positive measure set of unchanged tails some choice
of the finitely many phases works, and then so does an
open set of such choices by continuity. This proves
the lemma.
\end{proof}

\subsection{The mean number of solutions}
We record the point intensity calculation including the
reason why it holds at every prescribed value. On a
bounded closed rectangle in $\Re z>1/2$, almost surely
no $a$-point of $G$ lies on the boundary and none is
multiple, for each fixed $a$. For $a=0$ this follows from
nonvanishing. Otherwise restrict the supremum of $g$ on
an enlargement to be at most $M$. At a boundary hit one
of $O(\eta^{-1})$ sites of mesh $\eta$ has $g$ within
$C M\eta$ of a lift in $\cL_a$. At a multiple point one
of $O(\eta^{-2})$ sites has this property and
$|g'|\le C M\eta$. By Lemma~\ref{lem:block} and summation
over the lifts the respective probabilities are
$O_M(\eta)$ and $O_M(\eta^2)$. Send $\eta$ to zero, then
$M$ to infinity.

With a continuous bounded test of position and derivatives
at a root, average the expected sum over the perturbation
$a\e^u$, $|u|\le\eta$, using normalized area. For almost
every realization the sum tends to its unperturbed value
by simplicity and the boundary assertion. Jensen's bound
\eqref{eq:jens} supplies an integrable majorant independent
of the perturbation. On the other hand the change of area
for $g$ converts the perturbed sum to a position integral
with weight
\begin{equation}\label{eq:kac}
        |g'(z)|^2\sum_{\lambda\in\cL_a}
          \frac{\one_{\{|g(z)-\lambda|\le\eta\}}}{\pi\eta^2}.
\end{equation}
One may apply local changes of variables off the isolated
critical points, whose images have area zero. Use the
continuous joint density in Lemma~\ref{lem:block} and
its decay to take the limit in expectation. In particular
the intensity per unit area at real part $\sigma$ is
\[
                 \int_\C q_1(\sigma,a,v)\area(v).
\]
More generally fix $g(z)=\lambda$ in the joint density,
sum over the lifts and weight by $|g'(z)|^2$. This gives
the intensity with any Borel test of the derivatives,
by equality of measures from the continuous tests.

It follows that $M_1(a)=\cD_b(a)$, also for the half-strip
by monotone convergence. For bounded $b$, the decay bounds
give continuity of every $M_j$ including at zero and
vanishing at infinity. Positivity for $a\ne0$ follows by
integration in $s<\sigma<\min(1,s+b)$. For $j\ge2$, the
integrand vanishes for all sufficiently large $\sigma$,
since the term of 2 in $g'$ then dominates the rest
uniformly and hence the density vanishes near $g'=0$.
This settles the statements on $M_j$ in
Theorem~\ref{thm:many} apart from $M_1$ in the half-strip,
which we finish in Section~\ref{sec:remote}.

\section{Fourier comparison for several derivatives}
\label{sec:fourier}
Use $D$ for complex differentiation in this section.
At $z=\sigma+\ii v$, $s-h_0\le\sigma\le B+h_0$, $0\le v\le1$,
use one of the following two vectors, with $d$ fixed,
\begin{equation}\label{eq:systems}
          \big(D^i J(z)\big)_{0\le i<d},\qquad
          \big((D+R)^i J(z)\big)_{0\le i<d}.
\end{equation}
In the first case put $b_i=R^i$ and in the second put
$b_i=1$. Denote the vector by $T$. For a complex vector
$\xi$ write $\xi\cdot T=\Re\sum_i\overline{\xi_i}T_i$.

\begin{prop}\label{prop:compare}
Let $H$ be a monomial of fixed degree in values of $J$,
its fixed derivatives and their conjugates at any fixed
number of points of $K$. This includes $H=1$ and
$H=|J'(z)|^2$. There are $c,c'>0$ such that
\begin{equation}\label{eq:compare}
 \left|\Et H\e^{\ii\xi\cdot T}
         -\EE H^*\e^{\ii\xi\cdot T^*}\right|
                  \ll\e^{-c'L/R},
          \qquad |\xi_i|\le c/(r_\sigma b_i).
\end{equation}
In this estimate the locations of all evaluations may be
chosen arbitrarily before taking the averages. The constants
may depend on $A_0,d$ and the fixed degree and orders.
\end{prop}

\begin{proof}
For $n\le c_0 L/R$ we claim, for both measures,
\begin{equation}\label{eq:jetmoment}
          \|T_i\|_{2n}\ll b_i \frac{L^{1-\tau}}{R},
                  \qquad \tau=\min(\sigma,s_1).
\end{equation}
In the second vector the multiplier at $p^l$ is
$(R-l\log p)^i$. The terms with $l\ge2$ contribute
$O_i(1+R^i)$ absolutely, which is absorbed since $s_1<1$.
For the primes use
\begin{align*}
     \sum_{p\le L}p^{-\tau}(1+|\log(p/L)|)^i
           &\ll L^{1-\tau}/R,\\
     \sum_{p>L} p^{-2\tau}(1+\log(p/L))^{2i}
           &\ll L^{1-2\tau}/R .
\end{align*}
On $p\le\sqrt L$ the trivial sum over integers suffices.
On the remaining dyadic blocks relative to $L$ use the
elementary bound $\pi(x)\ll x/\log x$. The geometric sums
with polynomial weights converge uniformly for
$s-h_0\le\tau\le s_1$. This proves \eqref{eq:jetmoment} by
absolute summation below $L$ and \eqref{eq:multi},
\eqref{eq:mean} above $L$. For the first vector use
$(\log p)^i\ll R^i(1+|\log(p/L)|)^i$.

Choose $n=\lfloor c_1 L/R\rfloor$ with $c_1>0$ sufficiently
small. Then for sufficiently small $c$ in \eqref{eq:compare}
the real variable $x=\xi\cdot T$ has
$\|x\|_{2n}\le n/(4\e)$ by \eqref{eq:jetmoment}.
The exponential $\e^{\ii x}$ differs from its Taylor
polynomial of degree $n-1$ by at most $|x|^n/n!$. Even
with the weight $H$ the error in the mean is $O(4^{-n})$,
by Cauchy--Schwarz and \eqref{eq:maxnorm} with derivatives.

Every term in the polynomial times $H$ has both indices
at most $P^{n+O(1)}$. Before taking powers the sum of the
absolute coefficients, including frequencies and logarithms,
is at most $L^{C}$ for fixed $C$. Thus the total sum for
the weighted polynomial is at most $L^{C'(n+1)}$. Take
$c_1$ so small that both the indices and this last bound
are at most $Y^{1/4}$. Applying \eqref{eq:basic} proves
the proposition.
\end{proof}

The second choice in \eqref{eq:systems} is a triangular
change of variables with diagonal one. Its determinant
preserves volume. The direction of periodicity for the
logarithm must change with the coordinates. We make this
explicit next.

\section{Small sets and all determinations of a logarithm}
\label{sec:boxes}

Let $\Gamma$ denote the identity or the triangular map in
\eqref{eq:systems}, so $T=\Gamma(J,\ldots,J^{(d-1)})$.
Write $e_0=(1,0,\ldots,0)$. For any Schwartz test $\Phi$
we periodize in the form
\begin{equation}\label{eq:period}
            \sum_{\lambda\in\cL_a}
                           \Phi(T-\Gamma(\lambda e_0)).
\end{equation}
In the second system the shift is by
$\lambda(1,R,\ldots,R^{d-1})$. The imaginary parts of the
higher coordinates can therefore shift by much more than
the widths of the test.

\subsection{Transferring tests}
Use the Euclidean Fourier transform with kernel
$\e^{-\ii\xi\cdot x}$. For $a\ne0$ first periodize the
function $x\mapsto\Phi(\Gamma x)$ in $\Im x_0$ with
period $2\pi$. Fourier inversion then uses
$\Im\eta_0\in\Z$ and integration in all remaining real
frequencies. Up to the inversion constant the coefficient
is
\[
                    \widehat\Phi(\Gamma^{-{\rm T}}\eta)
\]
where the transpose is real. Translation by one logarithm
of $a$ only adds a factor of modulus one. In the original
exponential acting on $T$ the frequency is
$\xi=\Gamma^{-{\rm T}}\eta$.

Consequently if $\widehat\Phi$ is supported in the range
of \eqref{eq:compare} and bounded by a fixed power of $L$,
the weighted integrals of \eqref{eq:period} on the two
spaces differ by $O(\exp(-c''L/R))$, for some $c''>0$.
Indeed the frequency volume with counting measure in the
one discrete direction is at most a fixed power of $L$,
since the entries of $\Gamma$ are polynomial in $R$.
The assertion also holds with arbitrary translates of
$\Phi$, without a dependence on the translate.

\begin{lem}[Box bound]\label{lem:box}
Fix $C_0>0$ and widths
\[
                 r_\sigma b_i\le a_i\le L^{C_0},\quad
                                     0\le i<d.
\]
For any $x\in\C^d$ and any fixed $q\ge0$,
\begin{equation}\label{eq:box}
 \Et W^q\sum_{\lambda\in\cL_a}
       \one_{\{|T_i-(\Gamma(\lambda e_0))_i-x_i|\le a_i,\
                                      0\le i<d\}}
                          \ll\prod_{i<d}a_i^2.
\end{equation}
For $J^*$ and for $g$ on the torus this holds for arbitrary
positive widths, taking $W$ from the corresponding function.
\end{lem}

\begin{proof}
On the torus condition on the phases outside the reserved
block of Lemma~\ref{lem:block}. The weight is bounded by
a constant times the corresponding weight of the remaining
primes, since the block is bounded on $K$. The conditional
density after $\Gamma$ is bounded, since the determinant
is one. Its support in the first coordinate is a translate
of a fixed bounded set. Integrate the box in all the other
coordinates first. For the first coordinate integrate on
the support just described, translated for each lift.
These translates cover each point a bounded number of
times. The integral costs $O(a_0^2)$, uniformly even when
$a_0>1$. Finally take the mean of the remaining weight,
using \eqref{eq:maxnorm}. This proof also works for a
product of nonnegative Schwartz functions of
$(T_i-(\Gamma(\lambda e_0))_i-x_i)/a_i$.

Choose such a product majorizing the box and having its
Fourier transform in the range of \eqref{eq:compare}.
In each coordinate take the squared modulus of a Schwartz
function nonzero at zero with smooth compactly supported
Fourier transform, dilate by a sufficiently large constant
and multiply by a constant. The Fourier bound required
above follows from the widths. To include $W^q$ in height,
take a larger even integer $2l$ and use
\[
                W^q\ll 1+\int_{K'} |J(v)|^{2l}\area(v)
\]
by \eqref{eq:sub}, with $K'$ a fixed enlargement still
inside the half-plane of approximation. Use this enlarged
compact for the weights in Proposition~\ref{prop:compare}.
Transfer each integrand by
\eqref{eq:period} and Proposition~\ref{prop:compare}.
The torus estimate applies with the enlarged compact,
and the exponential error is smaller than the product
of the squared widths.
\end{proof}

Fixed constant multiples smaller than the lower limits
on the widths are allowed by enlarging the boxes.
In particular one can work with Taylor coefficients in
place of derivatives, making the same fixed changes of
scale. We use $W$ at various fixed even orders. The
degrees in \eqref{eq:compare} can be chosen after those
orders have been fixed.

\section{From a close group to small coefficients}
\label{sec:cost}

We prove \eqref{eq:upper} for bounded $b$, both for starting
points and for lists. Take $B_1$ in Lemma~\ref{lem:good}
large in terms of $s,m$. All errors from bad cells and
end intervals can be absorbed, since the last required
precision is $r^{2(m-1)}/R$. For $a=0$ there is no contribution
on good cells. Write $\lambda$ for a lift of $a\ne0$.

\subsection{One site}
Consider a disc of radius $C_0\eta$ about a fixed site
$z_0$ inside the strip in the translated coordinates, where
$\eta$ is small. Suppose $m$ solutions lie in this disc.
We bound the cost including a factor up to $C W^q$, with
$q=1$ for starting points and $q=m$ for lists. In a
dyadic range $M\le W<2M$, assume first $M\eta$ is smaller
than a sufficiently small constant. Cauchy's estimate gives
$|g_t'|\ll M$ near the disc. Thus all the solutions have
the same lift $\lambda$ and $|\lambda|\ll M$.

Let $v_1,\ldots,v_m$ be the displacements of these solutions
from $z_0$. On a disc of fixed small radius about zero the
holomorphic quotient
\[
                  \frac{g_t(z_0+z)-\lambda}
                            {\prod_{i=1}^m(z-v_i)}
\]
is $O_m(M)$ by the maximum principle. The bound holds on
the circle by separation from the $v_i$, and repeated
linear factors are cancelled with their multiplicities.
On $|z|\le\eta$ this gives $|g_t(z_0+z)-\lambda|\ll_m
M\eta^m$. By Cauchy's formula, if $\eta^m\ge L^{-B_1}$,
\begin{equation}\label{eq:jet}
        |D^i(J-\lambda)(z_0)|\ll M\eta^{m-i}
                                             \quad(0\le i<m).
\end{equation}
For $\eta R\le1$ one can replace $D$ by $D+R$ on the
left, since the extra terms cost powers of $\eta R$.
Here $D^0$ denotes the identity.

Put $\sigma=\Re z_0$. For $\eta\ge r_\sigma$,
Lemma~\ref{lem:box} in the second system gives a bound
for the expected cost at the site of
\begin{equation}\label{eq:site}
                  \ll_{m,A} M^{-A}
                         \prod_{j=1}^m \max(\eta^j,r_\sigma)^2
\end{equation}
for every fixed $A>0$. Take a moment of $W$ of order
greater than $A+2m+q$. This pays for $W^q$ and the
$M^{2m}$ from the widths. If $\eta R>1$, all
$\eta^{m-i}$ exceed $r_\sigma R^i$ for large $Y$, so
the first system gives the same estimate. If $M\eta$
exceeds the small constant used above, ordinary moments
of $W$ give $O_{m,A}(M^{-A}\eta^{m(m+1)})$, sufficient
for \eqref{eq:site}. The same proof on the torus, with
$g$ itself and ordinary coordinates, gives
\begin{equation}\label{eq:siteG}
                     O_{m,A}(M^{-A}\eta^{m(m+1)})
\end{equation}
for every small $\eta>0$, with no resolution constraint.

The dyadic factor will be useful later. The estimates
bound the expected cost even when some neighbours lie
outside the strip. We only need the site inside. On the
torus the random weight is based on the supremum of $g$.
In height, Jensen's bound on the good cells justifies
the proposed factor for all choices in the entire cell.

\subsection{Summing over the strip}
For $h\le 1/R$, split the strip into successive pieces of
width $1/R$, starting at $s$, with a possible shorter final
piece. In each piece let $\rho$ be $r_\sigma$ at its left
edge. Use a grid inside it of mesh
$\eta=\max(h,\rho)$, covering unit height by
$O(1/(R\eta^2))$ sites. Throughout the piece,
$\rho/\e\le r_\sigma\le\rho$. Each counted configuration
has its starting point within $O(\eta)$ of a site and its
chosen neighbours within $O(\eta)$ of the same site.
In particular \eqref{eq:site} applies with a fixed $C_0$.
Summing in $M$ and paying the mesh factor $\eta^{-2}$
leaves
\begin{equation}\label{eq:product}
       \prod_{j=2}^m\max(h^j,\rho)^2
                =\max_{1\le k\le m}h^{d_k}\rho^{2(m-k)} .
\end{equation}
Indeed the factors using $h^j$ form an initial segment,
and every choice in the maximum is bounded by the product.
This includes $h=0$.

For $k=m$ the sum over the pieces, with their factor $1/R$,
is $O(h^{d_m})$. For $k<m$ the positive power of $\rho$
decreases geometrically until $s_1$ is reached. The sum is
then
\[
          \ll h^{d_k}\left(r^{2(m-k)}/R+
                                L^{-2s_1(m-k)}\right)
          \ll h^{d_k} r^{2(m-k)}/R .
\]
When $h>1/R$ simply use a single grid of mesh $h$ in the
whole strip, with \eqref{eq:site} in ordinary coordinates.
The assertion for any remaining radii bounded below follows
from the cell moments. Integrating in the initial height
proves \eqref{eq:upper}. For the torus use \eqref{eq:siteG}
with $\eta=h$, proving the bound for every $h>0$ and hence
at zero by monotonicity.

For later use suppose $h\ge r$. Starting points within
$2h$ of either vertical edge contribute at most
\begin{equation}\label{eq:edge}
                         O_m(\mathcal E_m(h))
\end{equation}
per unit height. Indeed use a single grid of $O(1/h)$
sites of mesh $h$ on this narrow strip. By \eqref{eq:site}
the cost is at most a constant times
$h\max_{1\le j\le m} h^{d_j} r^{2(m-j)}$.
If $h\le1/R$ this suffices term by term, and otherwise
the maximum is attained at $j=m$. The analogue on the
torus with $\mathcal E_m^*$ follows by \eqref{eq:siteG}
for every $h>0$.

Under \eqref{eq:res} with $h\to0$ one has
$\mathcal E_m(h)=o(h^{d_m})$. For $j=m-1$ the ratio
in the sum is $r^2/(Rh^{2m})$. For $j<m-1$ use
$d_m-d_j=(m-j)(m+j+1)<2m(m-j)$ and
$h\ge(r/\sqrt R)^{1/m}$ eventually. A positive power
of $r$ absorbs any fixed power of $R$. The middle term
of \eqref{eq:error} has ratio $r/(R h^m)=o(1)$.

\section{Changing the value and testing the derivatives}
\label{sec:perturb}

We prove Theorem~\ref{thm:count} on a bounded strip.
Counts are discontinuous functions of the data. Smoothing
the target and the test on derivatives will suffice.
In particular we will not have to discard points where
the derivative is small.

\subsection{Two facts about boundaries}
We use Euclidean distance on $\R^n$. In a ball of radius
$M\ge1$, the volume within distance $\eta\le1$ of the
boundary of a convex set or of a polynomial test of fixed
complexity is
\begin{equation}\label{eq:tube}
                        O(M^{n-1}\eta).
\end{equation}
The bound holds for convex sets of empty interior and is
independent of the choices made on a convex boundary.

For the convex assertion we may use the closed convex
hull, since the interior of the closure of a convex set is
contained in the set. This last inclusion follows by taking
a small simplex around an interior point and approximating
the vertices. At each boundary point choose a supporting
unit normal. Group the points according to the index and
sign of a largest coordinate of this normal in modulus.
Each of the $2n$ groups is a Lipschitz graph over a subset
of the other coordinates, with constant bounded in terms of
$n$. Indeed, applying the two supporting inequalities at
any two points of a group bounds their difference in the
chosen coordinate in both directions. A grid of mesh
$\eta$ in the projection gives \eqref{eq:tube}.

For the polynomial assertion it suffices to treat the
zero set of one nonzero polynomial. This is the hypersurface
case of \cite[Main Theorem]{Wongkew}. We give the short
grid argument needed here. On a box with $N$ subdivisions
on each axis, at most $O(N^{n-1})$ closed subboxes meet
the zero set, with a constant depending only on $n$ and
the degree. In dimension one this is the root bound.
In higher dimensions consider first zeros on faces.
On each grid hyperplane use induction on dimension, allowing
also for at most the degree many parallel hyperplanes
where the restriction vanishes identically. In any remaining
subbox meeting the zero set the boundary is connected and
the polynomial has constant strict sign there. Choose
a coordinate with nonzero polynomial derivative. A line
in this direction through an interior zero has endpoints
of the same strict sign on the boundary. The derivative
vanishes somewhere on the segment, so induction on degree
finishes the bound. With mesh comparable to $\eta$, include
the adjacent boxes as well to obtain \eqref{eq:tube}.

We record a second estimate for later use. For a polynomial
$Q$ of degree at most $D\ge1$, normalized to have maximum
absolute coefficient one, on a fixed box of nonempty interior,
\begin{equation}\label{eq:smallpoly}
                \vol\{|Q|\le\eta\}\ll_D\eta^{1/D}.
\end{equation}
Somewhere on the box $|Q|\ge c>0$ by equivalence of norms.
On a ray from this point let $l$ be the length of the
sublevel set in the box. If $l>0$, choose $D+1$ points
there separated by at least $l/(3D+3)$, by deleting a
short interval after each choice. Interpolation back
at the initial point gives $c\ll_D\eta l^{-D}$. Integrate
over directions, using the bounded diameter of the box.

\subsection{The test in logarithmic coordinates}
The case $a=0$ follows from Lemma~\ref{lem:good}, since
a good cell contains no zero and $G$ never vanishes. Fix
$a\ne0$. If $F=\e^w$ locally and $F(z)=a$, then
\begin{equation}\label{eq:tri}
      (F',\ldots,F^{(k)})(z)
           =a\,\mathcal B(w',\ldots,w^{(k)})(z)
\end{equation}
where component $i$ of $\mathcal B$ is $w^{(i)}$ plus
a polynomial in the preceding derivatives. This follows
by differentiating $\e^w$ successively. In particular
$\mathcal B$ is a polynomial bijection with polynomial
inverse and real Jacobian one.

For the ordinary marks use
$E'=\mathcal B^{-1}(a^{-1}E)$, and for logarithmic marks
use $E'=E$. In either case, uniformly in $a,E$,
\begin{equation}\label{eq:front}
  \vol\{x:|x|\le M,\ \dist(x,\partial E')\le\eta\}
                       \ll M^C\eta \qquad(M\ge1,\ \eta>0).
\end{equation}
For $\eta\le1$ use \eqref{eq:tube} after scaling the test
by $a^{-1}$, which preserves its type. On $|x|\le M+2$
the size and Lipschitz constant of $\mathcal B$ are
$O(M^C)$. Apply the volume bound in its image, using
the trivial bound if the enlarged width exceeds one.
For $\eta>1$ the assertion is immediate.

\subsection{Following the solutions}
Use a closed cell of unit height, with the prescribed
convention on the edges for counting. On good cells take
$w=g_t$, and on the torus take $w=g$. We keep $E'$ fixed,
even when the value is changed. Put
\[
          \tau_i(\sigma)=r_\sigma R^i,\qquad
          \cJ(w)=(w',\ldots,w^{(k)}).
\]
Choose independent planar variables $u,v_1,\ldots,v_k$
of an even nonnegative Schwartz density $K_0$ of mass one,
whose Fourier transform is supported in a sufficiently
small ball about zero. Such a density is obtained as
in Lemma~\ref{lem:box}. For $0\le x\le1$ count
\begin{equation}\label{eq:path}
 w(z)\in\cL_a+xru,\qquad
 \cJ(w)(z)+x(\tau_i(\Re z)v_i)_{i=1}^k\in E'.
\end{equation}
When $k=0$ omit the second test throughout.

If the count changes, for some $x$ a solution meets the
spatial boundary, or a solution in the closed cell has
its perturbed mark on $\partial E'$. Indeed, in the absence
of either event the count is locally constant. Isolate
the finitely many roots at any fixed parameter in small
discs on which the mark stays inside or outside the test.
Rouch\'e's theorem preserves the numbers in the discs
with multiplicity. The compact complement stays free of
roots, since one can use the equation $\e^w=a\e^{xru}$.
This argument includes collisions inside a disc.

We estimate the change in the mean count. Use dyadic
ranges $[M,2M)$ for $W$ and $[H,2H)$ for
$1+|u|+\sum_i|v_i|$. On the torus take $W=1+\sup_K|g|$.
The change is at most $C M$ by \eqref{eq:jens} and
\eqref{eq:good}. In height use $J$ for the site estimates
below, in place of $w$, allowing for the error in
\eqref{eq:good} with $B_1$ large. On the torus use $g$.

For a hit on the spatial boundary, at one of $O(1/r)$
boundary sites of mesh $r$ we must have
\begin{equation}\label{eq:hit}
                \dist(J(z),\cL_a)\ll(M+H)r ,
\end{equation}
by Cauchy's estimate. At each site this costs
$O_A(M^{-A}(M+H)^C r^2)$ in the mean, including the
bound for the change. Use Lemma~\ref{lem:box} with a
sufficiently large moment, before taking the mean over
the noise. In height one may throughout restrict to
$H\le L$, the tail contributing $O_B(L^{-B})$ for
every fixed $B$ by independence and the Schwartz bound.

For a hit on the mark boundary, take a rectangular grid
of mesh comparable to $r$ inside the cell. At one site
we have \eqref{eq:hit} and
\[
       |\cJ(J)|\ll M,\qquad
       \dist(\cJ(J),\partial E')\ll
                     (M+H)(r+\tau_k(\sigma)).
\]
Indeed $\tau_i$ changes by a bounded factor within $O(r)$.
Cover the indicated marks by disjoint grid cubes of side
$r+\tau_k(\sigma)$, allowing common faces. Their total
volume is at most $C(M+H)^C(r+\tau_k(\sigma))$ by
\eqref{eq:front} with the width enlarged to include the
whole cubes. Applying Lemma~\ref{lem:box} to the value
and each cube gives a cost per site of
\[
        O_A\big(M^{-A}(M+H)^C r^2(r+\tau_k(\sigma))\big).
\]
Here and above the exponent $C$ can be fixed independently
of $A$. After summing in $M$ and integrating the independent
noise, the first grid costs $O(r)$. The second costs
\begin{equation}\label{eq:avgwidth}
        O\left(r+\int_s^{s+b}\tau_k(\sigma)\dd\sigma\right)
                   =O(r R^{k-1}).
\end{equation}
To see this, compare each grid column with the integral
over a width comparable to $r$, and use
$\int_s^{s_1} L^{-\sigma}\dd\sigma\le r/R$ and
$L^{-s_1}=o(r/R)$. This integration accounts for the
saving of one power of $R$ in the mark estimate.

\subsection{The perturbed mean}
Write $K_\eta(y)=\eta^{-2}K_0(y/\eta)$ for $\eta>0$.
Changing area as in \eqref{eq:kac}, and integrating the
independent marks in \eqref{eq:path} at $x=1$, gives the
cell integral of
\begin{equation}\label{eq:smooth}
 |w'|^2
   \sum_{\lambda\in\cL_a} K_r(w-\lambda)
   \left(\one_{E'}*\bigotimes_{i=1}^k K_{\tau_i(\sigma)}
                                             \right)(\cJ(w)).
\end{equation}
For $k=0$ the last factor is one. Images of the edges
and of critical points have area zero.

We detail the precision of this comparison. The periodized
factor has size $O(r^{-2})$ and Lipschitz constant
$O(r^{-3})$, by summing Schwartz bounds along a line
with spacing $2\pi$. The last factor is bounded by one
and has Lipschitz constant $O_k(\sum_i1/\tau_i)$ by
the $L^1$ norms of the differentiated kernels. By
Lemma~\ref{lem:good}, \eqref{eq:maxnorm} and
Cauchy--Schwarz, one may therefore replace $w$ on the
two spaces by $J,J^*$ and restore the discarded cells
in the polynomial averages, with error $O_B(L^{-B})$
for any prescribed $B$ on taking $B_1$ large enough.
Cut $E'$ to $|x|\le L$ at the same cost. For
$|\cJ(J)|\le L/2$ use the Schwartz tails, and
on its complement use the moment bounds. The argument
for $J^*$ is identical.

Before the sum over logarithms, the two kernel factors
now form a test with Fourier transform bounded by a
fixed power of $L$ and supported in the range of
\eqref{eq:compare} in the first system, since $r\ge r_\sigma$.
Use \eqref{eq:period} with weight $|J'|^2$ and integrate
over the cell. The two perturbed means agree up to
$O_B(L^{-B})$. The two grid estimates, the negligible
bad cells and the end estimates of Section~\ref{sec:approx}
prove \eqref{eq:count} and \eqref{eq:marks} for $b<\infty$.

\section{A progression moving to the right}\label{sec:remote}

We pass to $b=\infty$. Near $a=1$ a family of points
leaves every bounded strip. Their spacing tends to a
positive constant. They will affect counts and derivative
tests, but they give no close neighbours.

\subsection{One root per period}
Use $f=1$ for $\zeta$, and $f(p)=X_p$ for $G$, so that
in the region of absolute convergence all three functions
have the same coefficients up to the possible cutoff $X$.
For $a\ne1$ put
\begin{equation}\label{eq:far}
 \ell=\log 2,\quad \beta=\log_2 3,\quad
 \lambda_*=(a-1)/\alpha,\quad u=|\lambda_*|,\quad
 B=-\log u/\ell .
\end{equation}
Let $B_0$ be a sufficiently large fixed constant. For
$B\ge B_0+2$ the solutions to the right of $B_0$ are
simple, one near each $z_j$ given by
\[
      f(2)2^{-z_j}=\lambda_*,\qquad
      z_j=B+\ii(t_0+2\pi j/\ell),\qquad j\in\Z.
\]
More precisely, their displacements from these sites are
$O(u^{\beta-1})$, uniformly in all phases.

Indeed for $\sigma\ge B_0$ the series starting at $3$,
including any fixed number of derivatives, is
$O(3^{-\sigma})$. Off fixed discs of small radius $\rho$
about the sites,
\[
       |f(2)2^{-z}-\lambda_*|
                  \gg_\rho \max(2^{-\sigma},u),
\]
by periodicity and the simple zero of $2^{-w}-1$ at
$w=0$. The lower bound holds also on the circles. Apply
Rouch\'e's theorem there and compare the tail with
$u|z-z_j|$ at the root. If $B<B_0+2$ there is no root
with $\sigma\ge B_0+4$, by the same size comparison.
For $a=1$ there are no roots beyond $B_0$, by dominance
of the first nonconstant term.

Thus we may stop the bounded-strip argument at $B_0$
in the case of the progression and at $B_0+4$ otherwise.
There are no roots on the cutting line in either case.
In the first case there is a gap of width at least one
to the right of that line. Taking $h_0$ small, every
starting point with a neighbour lies in the bounded part.
The same cuts apply to $G$, for which $q_m$ vanishes
beyond the cut for $m\ge2$ by the proof in
Section~\ref{sec:density}.

\subsection{The expected contribution}
A deterministic count along the progression may be made
using the heights of the sites instead of the roots at
a cost of $O(1)$ points at the ends, even with restrictions
on the marks. There are $\ell Y/(2\pi)+O(1)$ sites.
In coordinates $z=z_j+w$, the phase of $2$ after vertical
translation is $\lambda_*/u$. The phases of the odd primes are
\begin{equation}\label{eq:rotation}
   y_p(j)=f(p)p^{-\ii t_0}\exp(-2\pi\ii j\log p/\ell).
\end{equation}
For $G$, condition on $X_2$. At any fixed site the other
translated phases have product Haar law, and the resulting
law of the mark is independent of $X_2$. Write $\mu_a$
for this law at a site of the full series. For any Borel
test $E$ its expected contribution per unit height is
exactly
\begin{equation}\label{eq:escape}
                       \frac{\ell}{2\pi}\mu_a(E).
\end{equation}
Indeed stationarity gives the expected count per unit
height by counting in an interval of integer length and
dividing by that length. Use site heights there, take
conditional expectation, and let the length tend to infinity.
This proof does not use independence between sites.

Without a restriction, \eqref{eq:escape} proves
\eqref{eq:count} in the half-strip. It proves the
claimed jump at $a=1$ by continuity in the bounded part.
At every other $a$ a single bounded strip suffices locally,
including at zero, since the series tends uniformly to
one as $\sigma\to\infty$. The counts are bounded uniformly,
as asserted in Theorem~\ref{thm:many}.

For $k\ge1$, either choice of derivatives at this root
has a law $\mu_a$ supported in a fixed ball and satisfying
\begin{equation}\label{eq:large}
                      \mu_a(E)\ll u^{-C_k}\vol(E).
\end{equation}
To see this, use the unrestricted random product in
$B-1\le\sigma\le B+1$, without conditioning on $X_2$.
This strip contains exactly the progression in question.
By Section~\ref{sec:density} its expected count with the
mark in $E$ is given by fixing $g=\log a$ in the joint
density of the logarithmic derivatives and the value,
and inserting $|g'|^2$. Only the logarithm near zero
is possible by absolute convergence. The derivatives
are bounded, and Lemma~\ref{lem:block} bounds the density by
$C^{1+B}\ll u^{-C_k}$. The change \eqref{eq:tri} has
Jacobian $|a|^{2k}\asymp1$. Use \eqref{eq:escape} to
deduce \eqref{eq:large}.

\subsection{The first derivative}
There is a finer description of the first mark. Set
\begin{equation}\label{eq:circle}
 c=-\ell(a-1),\qquad q=\alpha\log(3/2)u^\beta,\qquad
 d=\min(\beta-1,2-\beta)>0 .
\end{equation}
At the solution $z$ near $z_j$,
\begin{equation}\label{eq:unit}
                F'(z)=c+q\big(-y_3(j)+O(u^d)\big).
\end{equation}
Indeed $F'+\ell(F-1)$ cancels the term of index 2.
The term of index 3 changes by $O(q u^{\beta-1})$
between site and root, and the sum from 4 onwards is
$O(u^2)$. For $G$, the variable $-y_3(j)$ is uniform
on the circle. As $a\to1$, the ratio $q/|c|$ tends
to zero. Both the location and the radius will matter
in the convex examples.

\section{Polynomial tests on the progression}\label{sec:rotation}

We compare \eqref{eq:rotation} with Haar measure for the
marks in \eqref{eq:mark} and their logarithmic versions.
The essential choice is whether to smooth the test in
the space of marks or in a fixed number of angular variables.
Throughout this section $B\ge B_0+2$.

\subsection{Two elementary comparisons}
A monomial of odd-prime phases and their conjugates has
associated ratio $m/n$, with $m,n$ odd positive integers.
If $m\ne n$ and $m,n\le\exp(o(L))$, then
\[
          \left\|\log(m/n)/\ell\right\|_{\R/\Z}
                                    \ge\exp(-o(L)).
\]
Indeed compare $m/n$ with the nearest power of two in
logarithmic distance. After clearing denominators the
two integers are different and of size at most
$\exp(o(L))$. Summing a geometric progression, the
average of this monomial over the sites differs from
its Haar integral by at most $Y^{-1+o(1)}$. If $m=n$
the difference is zero. The estimates are uniform in
the initial phases, with the little-oh controlled by
the size bound on $m,n$.

We also specify the smoothing argument used twice below.
Suppose two probability measures on a fixed compact region
of $\R^n$, or on a fixed torus, have Fourier transforms
differing by $O_A(L^{-A})$ for every $A$ at frequencies
of norm at most $L^{s_3}$, with $s<s_3<1$. Given
$\eta=L^{-s_2}$ with $s\le s_2<s_3$, the difference of
the probabilities of a test is bounded, up to
$O_A(L^{-A})$, by the second measure of the $3\eta$-tube
of its boundary. In Euclidean space first intersect the
test with a ball containing the supports with margin one.
Enlarge and erode the test by $\eta$, using distance
from the set and its complement respectively. Convolve
both indicators with a nonnegative Schwartz density of
width $L^{-s_3}$ and Fourier support in the prescribed
ball, periodized on the torus. Outside radius $\eta$ the
kernel has mass $O_A(L^{-A})$, giving pointwise upper
and lower bounds up to this error. Both smoothed tests
have Fourier $L^1$ norm bounded by a fixed power of $L$,
using counting measure on the frequency lattice for a
torus. Fourier inversion and a second use of the kernel
tail give the claimed bound.

\subsection{Approximating the mark}
Write $F_j(w)=F(z_j+w)$. For each $1\le i\le k$ the
ordinary derivative at the root equals
\begin{equation}\label{eq:residue}
       \frac{1}{2\pi\ii}\int_{|w|=\rho}
               \frac{F_j^{(i)}(w)F_j'(w)}{F_j(w)-a}\dd w .
\end{equation}
The denominator is the sum of $\alpha\lambda_*(2^{-w}-1)$,
of modulus $\asymp u$ there, and a tail of absolutely
summed size $O(u^\beta)$. The numerators have absolutely
summed size $O(u^2)$. These bounds also hold for the sum
of the absolute coefficients in the odd phases. Increase
$B_0$ so the ratio of the tail to the leading denominator
has this norm at most $1/2$.

Truncate the underlying sums at $N\ge4$, $N\le X$ for
sections, and use $n_0$ terms of the geometric series
in the ratio. The resulting vector $A(y)$ is common
to the full series and sections and polynomial in the
odd phases. Its error, uniformly in the phases, is
\begin{equation}\label{eq:contour}
             \ll_k u^{-2}N^{-B/2}+(C u^{\beta-1})^{n_0}.
\end{equation}
Indeed the omitted tails with derivatives are
$O_k(N^{-B/2})$, by extracting $n^{-B/2}$ from the
absolutely convergent series. The denominator and its
truncation are both bounded below by a constant times $u$.
The geometric error follows by absolute summation.
For logarithmic marks apply the inverse of \eqref{eq:tri}
at the given $a$, with bounded coefficients since $a$
is near one. In either case the sum of the absolute
coefficients of $A$ is bounded, and its frequencies use
integers of logarithm $O_k((n_0+2)\log N)$, by multiplication
of the original indices. The contour integral does not
enlarge the frequency set.

\subsection{Moderate distances from one}
Fix $s<s_2<s_3<1$ and choose $\delta>0$ so that
$\delta C_k<s_2-s$ in \eqref{eq:large}. Suppose first
$u\ge L^{-\delta}$. For any prescribed $A_1>0$, we
obtain error $O(L^{-A_1})$ in \eqref{eq:contour} with
$N=\lceil L^{C_1}\rceil$ and $n_0=\lceil C_1 R\rceil$
for large enough fixed $C_1$. Thus the logarithms of
the frequency indices are $O_{A_1}(R^2)$.

At frequency $|\xi|\le L^{s_3}$ expand
$\exp(\ii\xi\cdot A)$ through degree
$\lceil C_2 L^{s_3}\rceil$. For large fixed $C_2$ the
uniform error is exponentially small in $L^{s_3}$ by
the real Taylor bound. The sum of the absolute coefficients
is at most $\exp(O(L^{s_3}))$ and the indices have
logarithm $O_{A_1}(L^{s_3}R^2)=o(L)$. The monomial
comparison therefore costs $Y^{-1+o(1)}$. Replacing the
approximations by the true marks on both sides costs
$O(L^{s_3-A_1})$. We have proved the required Fourier
comparison to every fixed power of $L^{-1}$.

Smooth in the space of marks at $\eta=L^{-s_2}$.
For a polynomial test the cost of the boundary is
$O(u^{-C_k}L^{-s_2})=O(r)$ by \eqref{eq:large} and
\eqref{eq:tube}. The same conclusion in this range
holds for every convex test.

\subsection{Very small distances from one}
For $0<u<L^{-\delta}$ take $A_2$ so large that
$\delta(A_2/D-C_k)>s$ for the prescribed complexity $D$.
Now one can achieve error $O(u^{A_2})$ with \emph{fixed}
$N,n_0$ in \eqref{eq:contour}, since
$N^{-B/2}=u^{(\log_2 N)/2}$. In particular the number
of angular variables and all trigonometric degrees are
bounded independently of $L,u$.

Discard identically zero polynomials in the test, recording
their sign, and normalize all others as in
\eqref{eq:smallpoly}. For each of them the sign at the
true mark agrees with that at $A(y)$ unless
\begin{equation}\label{eq:zone}
                      |Q(A(y))|\le C u^{A_2},
\end{equation}
by a uniform derivative bound on a fixed ball.
The Haar probability of this zone is $O(u^{A_2/D-C_k})$.
Indeed it implies the same bound with an enlarged constant
on $|Q|$ at the true mark of the random product, so one
can use \eqref{eq:large} and \eqref{eq:smallpoly}. This
step uses the density of the true mark in the full product,
even when $A$ uses very few primes.

On the fixed torus both the substituted test and each
zone \eqref{eq:zone} have boundary tubes of volume
$O(\eta)$ uniformly in the coefficients. Remove any
identically constant sign conditions after substitution.
Use finitely many overlapping angular charts with
coordinates $\tan((\theta-\theta_0)/2)$ bounded and
bounded distortion, covering also a margin about every
point in at least one chart. Clearing positive denominators
gives ordinary real polynomials of bounded degree.
Apply \eqref{eq:tube} on the charts. The monomial
comparison up to frequency $L^{s_3}$ is available since
the primes are fixed and the logarithms of the indices
are $O(L^{s_3})$. Smooth on this torus with $\eta=r$.
It follows that the site frequency of each zone is
$O(r)$, and that the substituted test has discrepancy
$O(r)$. Restoring the true tests on both sides costs
$O(r)$ as well.

Combining the two ranges with \eqref{eq:escape} and
the bounded-strip result completes the proof of
Theorem~\ref{thm:count}.

\section{Convex tests at the escaping points}
\label{sec:convex}

We prove Theorem~\ref{thm:convex}. In coordinates centred
at $c$ and scaled by $q$, both sets of marks are close
to the unit circle by \eqref{eq:unit}. A line is easy to
test on this circle. A convex polygon with arbitrarily
many sides is a different matter.

\subsection{A test allowed to vary}
Take $\zeta$, $U=Y$, $a=1+\exp(-Y)$. In the normalized
coordinates take the convex hull of all marks on the
progression in the given height interval. Use its image
under $w\mapsto c+qw$ as $E(Y)$. All the corresponding
deterministic marks pass the test. If a random mark with
leading direction $e$ passes, a vertex has projection
at least $1-Cu^d$ onto $e$ in the normalized coordinates.
Each vertex is within $Cu^d$ of its own leading direction.
Since $1-\cos\theta\gg\theta^2$ for $|\theta|\le\pi$,
the direction of one of the deterministic sites must be
within angle $O(u^{d/2})$ of $e$. The probability is
$O((Y+1)u^{d/2})=o(1)$. The bounded-strip comparison
and \eqref{eq:escape} prove (i).

\subsection{Each fixed convex set}
We first prove \eqref{eq:conv} along every sequence.
If $a$ stays away from one or equals one, a bounded strip
suffices. Passing to a subsequence it remains to consider
$a\to1$, $a\ne1$. The leading directions $-y_3(j)$
have discrepancy tending to zero on arcs, uniformly in
the initial angle. For each nonconstant harmonic this
follows by geometric summation since $\beta$ is irrational.
Approximation of continuous functions followed by a
partition into a fixed number of short arcs gives the
uniform assertion for arcs. Changing the two ends of the
index interval by $O(1)$ sites makes no difference.

On a circle of radius $q$, a band of width $\eta q$
about any line occupies angular length $O(\sqrt\eta)$
for $0<\eta<1$, by projection onto a normal. This deals
with sets contained in a line, by \eqref{eq:unit}.
For a full-dimensional set we need only consider
$0\in\partial E$ and the disc $|z-c|\le2q$ meeting
$\partial E$. Otherwise membership is constant for all
marks under consideration when $u$ is small.

In orthonormal coordinates about zero the closure of $E$
is locally the epigraph of a convex Lipschitz function
$\phi$ with $\phi(0)=0$. To see this, direct the vertical
axis toward an interior ball centred on it. The vertical
sections over a small interval contain the same positive
height. A supporting line at zero gives a finite lower
bound for these sections since the centre of the ball is
strictly on its interior side. Their lower endpoints form
a finite convex function, Lipschitz on a smaller interval.

Write $x_c$ for the horizontal coordinate of $c$. Since
the disc meets this graph, $|c|\ll|x_c|+q$, hence
$|x_c|\gg|c|$ as $q/|c|\to0$. Throughout the disc the
graph uses the same side of zero, with all its slopes
within $o(1)$ of the corresponding one-sided derivative
at zero, by monotonicity. It is within $o(q)$ of the line
of this slope through $(x_c,\phi(x_c))$. Thus membership
agrees with a half-plane test on the leading circle
except in a band of width $o(q)$, even after allowing
for \eqref{eq:unit} and arbitrary boundary choices.
The arc estimate shows that the deterministic and Haar
frequencies differ by $o(1)$. This proves \eqref{eq:conv}.

\subsection{No prescribed rate for all fixed sets}
It remains to keep infinitely many of the polygon tests
visible on one convex boundary. Given $\epsilon$ as in
(ii), put $\delta_n=2^{-n}$ for $n\ge1$ and choose
$Y_n\to\infty$ increasing so fast that
\[
           \epsilon(Y_n)+(\log Y_n)^{-s}\le\delta_n^2 .
\]
Use $\zeta$ and $U=Y_n$. For positive $x_n$ set
\[
 c_n=x_n(1+\tfrac34\ii\delta_n),\qquad
 a_n=1-c_n/\ell,\qquad q_n=\log(3/2)(|c_n|/\ell)^\beta .
\]
These are exactly the centres and radii in \eqref{eq:circle}.
Choose the $x_n$ successively small enough that the
progression exists and
\begin{equation}\label{eq:separation}
   x_{n+1}\le x_n/100,\qquad
   q_n\le\delta_n x_n/1000,\qquad
   (Y_n+1)x_n^{d/2}\le\delta_n^2 .
\end{equation}
Let $E$ be the closed convex hull of zero and all the
deterministic marks on these progressions in their respective
intervals. It is compact and has nonempty interior, since
for large $n$ there are marks with leading directions close
to three equally spaced points on the unit circle.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
 \draw[ink!55] (0,0) circle(1.45);
 \filldraw[fill=link!8,draw=link,thick] (10:1.45)
 \foreach \t in {58,90,143,189,224,275,316}{--(\t:1.45)} --cycle;
 \foreach \t in {10,58,90,143,189,224,275,316}
    \fill[link] (\t:1.45) circle(1.45pt);
 \draw[ink,->,thick] (0,0)--(116:1.45)
                                  node[above left] {$e$};
 \draw[ink,dashed] (116:1.45) ++(26:-1.1)--++(26:2.2);
 \fill[ink] (0,0) circle(1pt) node[below] {$0$};
 \node[align=center,text=ink] at (0,-1.96)
                           {One circle after rescaling};
\end{scope}
\begin{scope}[shift={(3.5,-.85)}]
 \draw[ink!55,->] (-.28,0)--(5.35,0);
 \draw[ink!55,->] (0,-.5)--(0,2.5);
 \fill[ink] (0,0) circle(1pt) node[below left] {$0$};
 \foreach \x/\y/\r/\lab in {.55/.09/.04/{n+1},2.24/.52/.17/{n},4.34/1.99/.27/{n-1}}{
   \draw[link,fill=link!8] (\x,\y) circle(\r);
   \fill[link] (\x,\y) circle(.9pt) node[above=6pt] {$c_{\lab}$};
 }
 \draw[ink,dashed] (.08,-.39)--(5.10,1.31);
 \draw[ink,->,thick] (2.24,.52)--(2.64,-.67)
                            node[right] {$e$};
 \node[align=center,text=ink] at (2.48,-1.11)
                            {A direction exposing one group};
\end{scope}
\end{tikzpicture}
\caption{Projection onto $e$ detects a missing arc.
For a single fixed hull, choose directions for which the
other groups project strictly below the relevant centre.
The separations and radii on the right are schematic.}
\label{fig:hull}
\end{figure}

Consider the unit normals
\[
          e=(p,-1)/\sqrt{1+p^2},\qquad
                .95\delta_n\le p\le1.05\delta_n .
\]
They occupy angular length $\gg\delta_n$. For the
functional $p\Re z-\Im z$ the centre $c_n$ gives at least
$.20\delta_n x_n$. All other groups and zero are strictly
below this level, as indicated in Figure~\ref{fig:hull}.
Indeed later centres with their discs of radii $2q_j$
give at most $.02\delta_n x_n$ by \eqref{eq:separation}.
For $j<n$ one has $\delta_j\ge2\delta_n$ and the whole
disc gives negative values, by the same inequalities.

If a mark of the product of leading direction $e$ belongs
to $E$, its projection on $e$ exceeds that of $c_n$.
Some mark of group $n$ must match or exceed its projection.
As in (i), this requires angular distance $O(x_n^{d/2})$
from one of $O(Y_n+1)$ leading directions. Hence the
product misses a proportion at least
\[
                 c_1\delta_n-O((Y_n+1)x_n^{d/2})
                                        \gg\delta_n
\]
of the test in the sense that this much probability lies
outside $E$. Every deterministic mark of group $n$ lies
in $E$. The bounded-strip contribution to the difference
is $O(\delta_n^2)$. By \eqref{eq:escape} the discrepancy
divided by $\epsilon(Y_n)$ tends to infinity along this
sequence. This proves (ii).

\section{Interpolating at all the neighbours}\label{sec:taylor}

We prove the quantitative law in Theorem~\ref{thm:tested}.
A direct Taylor argument suggests replacing each observed
solution by a root of a polynomial. When several roots
are close, the displacement of one root can be much larger
than the error in the coefficients. Instead we adjust the
polynomial to have \emph{all} the observed roots. Its
coefficients will change by at most a constant times the
Taylor error, even at a multiple root.

By Section~\ref{sec:remote} we may use a bounded strip.
In height take $h\ge r$ for now. Only $h$ smaller than a
sufficiently small fixed constant will need proof, since
for radii bounded below we have the bounds of
Section~\ref{sec:cost}. The constant can depend on the
disc of the function test. For $a=0$ apply
Lemma~\ref{lem:good} directly, so take $a\ne0$.

\subsection{A centre and two counting rules}
Use the centre $\sigma+\ii t$ with $\sigma\in[s,s+b]$.
For $G$ take centre $\sigma$. Count eligible starts in the
disc of radius $h$ about the centre. Each such start has
its \emph{own} disc of radius $h$ for the neighbour test.
Apply the test \eqref{eq:test}, using the actual real part
of the start. Let $S_h$ be this local sum, either with a
mean over the lists for each start or with the sum over
lists. We impose no strip restriction at this stage.
For the comparison in this section assume
\begin{equation}\label{eq:resolved}
         h^m\ge r_\sigma,\qquad
         D_m=m(m+1),\qquad
         \tau=\max(h,r_\sigma/h^m).
\end{equation}
On the torus alone there is no restriction on $h>0$
and we may take $\tau=h$. For transferring from height
we will also use the larger $\tau$ on the torus.

Write $J$ for the short logarithm in height. On the torus
we may use $J^*$ or $g$ in its place. For a lift
$\lambda\in\cL_a$ set
\begin{equation}\label{eq:coeff}
       c_i=\frac{J^{(i)}(\sigma)/i!-\lambda\one_{i=0}}
                             {h^{m-i}},\qquad
       Q_c(Z)=\sum_{i=0}^m c_i Z^i .
\end{equation}
Throughout, a site estimate in height or with $J^*$ for
the actual function is made on good cells. With $g$
there is no exceptional event from truncation.

The polynomial rule $S(c)$ is as follows. Use zero if
$c_m=0$ or if $Q_c$ has a repeated root. Otherwise sum
over the roots $w_1$ of $Q_c$ with
\begin{equation}\label{eq:start}
       |w_1|\le1,\qquad |w_j-w_1|\le1\quad (2\le j\le m)
\end{equation}
for all other roots $w_j$. For each ordering put
$u_i=w_{i+1}-w_1$, $1\le i<m$, and take the test at
\begin{equation}\label{eq:polymark}
       \left(\sigma+h\Re w_1,\ u,\ c_m,\
                          c_m Z\prod_{i=1}^{m-1}(Z-u_i)\right).
\end{equation}
Average over the $(m-1)!$ orders, or sum in the case
of lists. Dependence on $\sigma,h,\Psi$ is understood.
The rule is bounded by $m!$, and on its support
$|c|\ll_m |c_m|$ because all roots have modulus at most
two.

\begin{lem}[Cost of moving the coefficients]\label{lem:move}
Let $\langle\cdot\rangle$ denote the mean with the good
cell indicator, or the full torus mean when using $g$.
For a fixed vector $y\in\C^{m+1}$ and $H=1+|y|$,
\begin{equation}\label{eq:move}
 \left\langle\left|S_h-
          \sum_{\lambda\in\cL_a}S(c+\tau y)\right|\right\rangle
                        \ll H^{C_1}\tau h^{D_m}.
\end{equation}
Here $C_1$ is fixed. The same bound holds for the expected
number in this window of eligible starts, or lists, for
which the neighbour disc does not contain exactly $m$
simple solutions.
\end{lem}

\subsection{Matching the roots}
We prove the lemma in dyadic ranges $M\le W<2M$ as in
Section~\ref{sec:cost}. Put $T=M+H$. The actual number
of choices is $O(M^m)$ by Jensen's bound. The perturbed
polynomial rule has $O(T)$ possible lifts, since for a
nonzero contribution
\[
     |c+\tau y|\ll |c_m+\tau y_m|\ll T,\qquad
                 |J(\sigma)-\lambda|\ll h^m T .
\]
If $hT$ exceeds a sufficiently small fixed constant,
use moments of $W$ to bound the contribution by
$O_A(M^{-A}T^{C_2}h^{D_m+1})$ for any fixed $A$,
using $1\ll (hT)^{D_m+1}$. The exponent $C_2$ does
not depend on $A$.

Suppose then that $hT$ is small. If an actual eligible
start occurs, the division by $m$ linear factors in
Section~\ref{sec:cost} gives $|c|\ll M$ for some lift,
using Cauchy's estimate for the last coefficient. If
the polynomial rule has an eligible start, $|c|\ll T$
as above. Thus if either rule has a start there is a
unique relevant lift, since $h^mT$ is small. Use
\[
               D(Z)=\frac{F(\sigma+\ii t+hZ)-a}{ah^m}
\]
or the corresponding expression for $G$. On every
required fixed disc, including $|Z|\le5$ and an
enlargement of the test disc by four,
\begin{equation}\label{eq:expand}
                      D(Z)=Q_c(Z)+O(hT).
\end{equation}
Indeed the logarithm minus $\lambda$, divided by $h^m$,
has this expansion by Taylor's formula and
\eqref{eq:good} with $L^{-B_1}/h^m\le h$. The exponential
costs $O(h^mT^2)=O(hT)$ since $m\ge2$. There is no
dependence on the size of $a$.

If $D$ has $m$ roots in $|Z|\le3$ with multiplicities,
let $P$ be the monic polynomial with these roots. The
polynomial of degree at most $m-1$ given by
\begin{equation}\label{eq:interpolate}
 I(Z)=\frac1{2\pi\ii}\int_{|w|=4}
      \frac{D(w)-Q_c(w)}{P(w)}
                      \frac{P(w)-P(Z)}{w-Z}\dd w
\end{equation}
has coefficients $O(hT)$. Indeed $|P(w)|\ge1$ on the
circle and the difference quotient has bounded coefficients.
By Cauchy's formula $D-Q_c-I$ is divisible by $P$ on
the open disc of radius four. Consequently
\[
                      Q_c+I=c_m P .
\]
The same construction applies to any selection of $m$
indices there. It never divides by a distance between
two roots.

Exclude for the moment $|c_m|\le C_3\tau T$ with $C_3$
large enough. If the actual rule has a start, choose $m$
roots within radius two. On $|Z|=3$ one has $|P(Z)|\ge1$,
so \eqref{eq:expand} and Rouch\'e's theorem show that
$D$ has exactly $m$ roots inside radius three. If it is
the polynomial rule that has a start, apply Rouch\'e's
theorem first with $Q_{c+\tau y}$ in place of $c_mP$.
Again $D$ has exactly $m$ roots there. Form $P$ with
these roots in either case.

Join $Q_{c+\tau y}$ to $c_mP$ by the straight segment in
coefficient space. Throughout, all roots stay inside
radius three. To see this, use Rouch\'e's theorem from
the endpoint with all roots in radius two, since the
movement is $O(\tau T)$ and the leading coefficient has
modulus at least $(C_3-1)\tau T$ there. At the last
endpoint, for each possible starting root $w_1$ also
move the leading factor from $c_m$ to $D^{(m)}(w_1)/m!$
at fixed roots. This is the actual $V_h$, and costs
$O(hT)$ in each coefficient by \eqref{eq:expand} and
Cauchy's estimate. At a retained start the actual
translated function $D(w_1+Z)$ differs from
$V_h P(w_1+Z)$ in test norm by $O(hT)$, by the same
expansion and the coefficient bound on $I$.

\subsection{Mapping a boundary to coefficient space}
Set $n=2m+2$, the real dimension both of the coefficient
vector and of the vector of ordered roots with leading
coefficient. In the latter variables consider all the
following sets, allowing every permutation.
\begin{itemize}
\item Two roots coincide, or an equality holds at a
boundary in \eqref{eq:start}.
\item The vector of the first three entries in
\eqref{eq:polymark} is on the boundary of the test in
the following sense. Take the boundary of the
\emph{inverse image} of $E$ under the indicated real
affine map from the roots and the leading coefficient.
\end{itemize}
The second convention also handles a sign condition
which becomes identically zero after substitution.
The inverse image is convex or a polynomial test of
bounded complexity. Each of the listed sets in a ball
of radius $O(T)$ can be covered by
$O(T^{C_4}\tau^{1-n})$ cubes of side $\tau$, by
\eqref{eq:tube} applied to a slightly enlarged tube.
The map to coefficients
\[
               (w_1,\ldots,w_m,v)\longmapsto
                          v\prod_{j=1}^m(Z-w_j)
\]
is polynomial, with Lipschitz constant $O(T^{C_5})$
there. Thus the images and their $O(\tau T)$-neighbourhoods
have covers of the same form in coefficient space,
with an increased exponent of $T$. Add the excluded set
$|c_m|\le C_3\tau T$ inside $|c|\ll T$, which has
such a cover directly.

A path meeting one of these boundaries forces the
original $c$ into this cover. This includes an excess
of roots or a repeated root in a counted configuration,
by the preceding argument. For each covering cube
Lemma~\ref{lem:box} applies in the ordinary system with
widths comparable to $\tau h^{m-i}$ in coordinate $i$.
Indeed
\begin{equation}\label{eq:fits}
               \tau h^{m-i}\ge r_\sigma R^i
                                  \qquad (0\le i\le m)
\end{equation}
in height. If $hR\le1$ use $\tau\ge r_\sigma/h^m$.
If $hR>1$ use $\tau\ge h$ and $r_\sigma\le r$.
Thus the cost, including any fixed power of $W$ and
summing the lifts, is at most
\begin{equation}\label{eq:cross}
  C_A M^{-A} T^{C_6}\tau^{1-n}\tau^n h^{D_m}
                  = C_A M^{-A} T^{C_6}\tau h^{D_m}
\end{equation}
by taking a higher moment for the dyadic saving. The
exponent of $T$ is independent of $A$.

Outside these events the roots can be followed
continuously, the admissible starts and orders agree
and the sharp restriction is unchanged. For the
Lipschitz factor, the test polynomial in \eqref{eq:polymark}
is Lipschitz in $u,v$ with at most polynomial cost in $T$
on the prescribed disc. It suffices to bound in mean the
change of each real coordinate in the first three entries.
Write the difference in absolute value as the integral,
over thresholds in an interval of length $O(T)$, of the
indicator that the endpoints lie on different sides.
For every threshold crossed we may use \eqref{eq:cross}
with this additional half-space, including all orders.
If a coordinate is constant it has no cost. Integrating
therefore gives the same bound with a larger exponent
of $T$. Finally the $O(hT)$ error for the actual function
costs at most $O_A(M^{-A}T^{C_7}h^{D_m+1})$ by
Lemma~\ref{lem:box} on $|c|\ll T$. Summing the dyadic
bounds proves Lemma~\ref{lem:move}.

\section{Transferring the rule and integrating the centres}
\label{sec:limit}

In a resolved window the preceding lemma allows us to
move the coefficients by the amount needed for Fourier
comparison. We can now evaluate a test of the roots
without writing it as a smooth function of the coefficients.

\subsection{Smoothing at a centre}
With $S(c)$ as in Section~\ref{sec:taylor}, put
\begin{equation}\label{eq:Pm}
          P_{\sigma,a}(v)=\sum_{\lambda\in\cL_a}
                    p_{\sigma,m}(\lambda,0,\ldots,0,v)
\end{equation}
with $m-1$ zeros. For \eqref{eq:resolved} we claim
\begin{equation}\label{eq:rootmeasure}
  h^{-D_m}\Et S_h
    =\int_{\C^{m+1}} S(c)\,P_{\sigma,a}(c_m)
                                    \prod_{i=0}^m\area(c_i)+O(\tau).
\end{equation}
The same formula with $\EE$ holds on the torus, with
$\tau=h$ for every sufficiently small $h>0$.

First compare the height mean with the torus mean.
In Lemma~\ref{lem:move} average $y$ with an even
nonnegative Schwartz density of mass one, with Fourier
support in a sufficiently small ball. The error stays
$O(\tau h^{D_m})$. By \eqref{eq:bad} the discarded actual
sums are negligible on the two spaces. In the smoothed
polynomial rules, restore all cells and replace $S(c)$
\emph{before} smoothing by $S(c)\one_{|c|\le L}$. These
steps cost $O_B(L^{-B})$ for any prescribed $B$, on
choosing $B_1$ large. Indeed even on bad cells the sum
of the absolute values of the polynomial tests is
$O(W+1+|y|)$, by the support estimate in the proof of
Lemma~\ref{lem:move}, now using $J$ or $J^*$ alone.
The cutoff can matter only if $W+1+|y|\gg L$. Use
\eqref{eq:maxnorm} and the moments of the auxiliary
density. We may take $L^{-B}=o(h^{D_m+1})$ since
$h\ge r$.

The truncated test convolved in the coefficient vector
at width $\tau$ is Schwartz. In the original derivative
coordinates its Fourier transform is bounded by a fixed
power of $L$ by the volume of the cutoff and the change
of scale \eqref{eq:coeff}. By \eqref{eq:fits} its Fourier
support lies in the range of \eqref{eq:compare}, allowing
for the fixed factorials. Use \eqref{eq:period} in the
first system, with no extra weight. The means of the
smoothed polynomial sums differ by an exponentially
small amount. Applying Lemma~\ref{lem:move} in both
directions, with $J^*$ on the torus, compares the actual
means to precision $O(\tau h^{D_m})$.

\subsection{The full random product}
On the torus use Lemma~\ref{lem:move} again, with $g$,
$y=0$ and $\tau=h$. Change variables in its coefficient
density by \eqref{eq:coeff}. The Jacobian is
$\prod_{i<m} h^{2(m-i)}=h^{D_m}$. After cancellation
of this factor the density in the integral is
\[
        \sum_{\lambda\in\cL_a}p_{\sigma,m}
          (\lambda+h^m c_0,h^{m-1}c_1,\ldots,hc_{m-1},c_m).
\]
On the support of $S$, $|c|\ll_m |c_m|$. By
Lemma~\ref{lem:block} and the mean value inequality,
the difference from $P_{\sigma,a}(c_m)$ is
$O_A(h(1+|c_m|)^{-A})$ for every fixed $A$. Indeed
the first derivatives of the density decay to arbitrary
order and summing along a translated line of points of
spacing $2\pi$ loses at most one power. The volume of
the remaining coefficients at fixed $c_m$ is at most
polynomial in $|c_m|$. This proves \eqref{eq:rootmeasure}
on the torus and hence in height. In particular the
integral there is bounded uniformly in $\sigma,a$.
The assertion about exceptional starts follows at a
resolved centre with the same error from
Lemma~\ref{lem:move} with $y=0$.

\subsection{Summing the errors}
Use centres with real parts in $[s+h,s+b-h]$ in the
bounded strip. For a half-strip use a bounded cut as
in Section~\ref{sec:remote}. Write $\mathcal S_h$ for
the global sum with the prescribed strip restriction
on starts, or its expectation in unit height on the
torus. Put $\mathcal Y=Y$ in height and $\mathcal Y=1$
on the torus. We obtain
\begin{equation}\label{eq:global}
 \frac{\mathcal S_h}{\mathcal Y}
  =\frac{h^{d_m}}\pi\int_s^{s+b}\int_{\C^{m+1}}
           S(c) P_{\sigma,a}(c_m)
              \prod_{i=0}^m\area(c_i)\dd\sigma
                          +O(\mathcal E_m(h)),
\end{equation}
using $\mathcal E_m^*$ on the torus.

Indeed integrate the local sum in the centre. A start
at least $2h$ from the vertical edges is seen over area
$\pi h^2$, independently of its mark and neighbours.
The starts with smaller coverage cost at most
\eqref{eq:edge} after division by this area. No start
outside the horizontal range of the strip is included.
In height, the mean extends past the ends of the interval.
Use Section~\ref{sec:approx} for the bounded end intervals
and for the normalization by $Y+20$. On the torus the
expected measure of the tested starts is invariant under
vertical translation, giving the same area factor per
unit height. This explains the exponent $D_m-2=d_m$
and the factor $1/\pi$.

The integral error after this division over resolved
centres is
\[
  \ll h^{d_m}\int_s^{s+b}\max(h,r_\sigma/h^m)\dd\sigma
       \ll h^{d_m+1}+\frac{r h^{d_m-m}}R
\]
on the bounded strip. Over the remaining centres one
has $h^m<r_\sigma$, and $h\ge r\ge r_\sigma$. Use
\eqref{eq:site} with $\eta=h$. After division by the
area, the resulting bound is
\[
             \ll_m \max_{1\le j<m}
                          h^{d_j}r_\sigma^{2(m-j)} .
\]
It also pays for the predicted term there, since
$h^{d_m}\le h^{d_{m-1}}r_\sigma^2$. Each positive
power of $r_\sigma$ integrates with the saving $1/R$
as in Section~\ref{sec:cost}. The bad cells remain
negligible after division by $h^2$. Extending the
predicted integral to the full strip costs $O(h^{d_m+1})$
by the uniform bound on the integrand. This proves
\eqref{eq:global}, including the same error bound for
exceptional starts with zero main term. On the torus
all centres are resolved and only the first error term
is needed.

For $0<h<r$ in height, \eqref{eq:upper} suffices directly.
Indeed $h^{d_m}\le r^{2(m-1)}/R$ for large $Y$ since
$d_m-2(m-1)=m(m-1)>0$. This handles the remaining radii,
with the same argument for lists.

\section{The two factors in the law}\label{sec:jacobian}

The arithmetic factor in \eqref{eq:global} depends on
the leading coefficient only. Fix $c_m=v\ne0$ and set
\[
         Q_c(Z)=v\prod_{i=1}^m(Z-z_i),\qquad
         \Delta(z)=\prod_{i<j}(z_j-z_i).
\]
The map from distinct ordered roots to the lower
coefficients has real Jacobian $|v|^{2m}|\Delta(z)|^2$.
Indeed the matrix of evaluations of variations of the
lower coefficients at the $z_i$ is Vandermonde.
By differentiating $Q_c(z_i)=0$ these evaluations equal
$-Q_c'(z_i)\dd z_i$, and
$\prod_i|Q_c'(z_i)|=|v|^m|\Delta(z)|^2$. Divide by the
absolute Vandermonde and square to obtain the real
Jacobian. The map covers its image $m!$ times off the
null sets already excluded.

In the sum over starts in \eqref{eq:start} each of $m$
terms gives the same integral by permutation. Take
$z_1$ as the start and put $u_i=z_{i+1}-z_1$ for
$1\le i<m$. The integration region is now
$|z_1|\le1$, $|u_i|\le1$. The translated polynomial is
\[
                      v Z\prod_{i=1}^{m-1}(Z-u_i)
\]
and the squared Vandermonde is
\[
       |\Delta(0,u_1,\ldots,u_{m-1})|^2
                  =\left|\det(u_i^j)_{1\le i,j<m}\right|^2 .
\]

The one remaining dependence on $z_1$ is through the
abscissa $\sigma+h\Re z_1$ in \eqref{eq:polymark}.
Replacing it by $\sigma$ costs $O(h)$ inside the
normalized integral, including the sharp test. Indeed
the Lipschitz factor changes by at most $h$, and for
a change of membership one must have $(\sigma,u,v)$
within $h$ of $\partial E$. Use \eqref{eq:tube} in
these variables on $|v|\le1$ and on successive dyadic
ranges of $|v|$. The other coordinates are bounded.
The rapid decay of $q_m$ pays for every polynomial
factor in these volume bounds.

The integral in $z_1$ now contributes area $\pi$,
cancelling $1/\pi$ in \eqref{eq:global}. The factor
$m/m!$ is $1/(m-1)!$. The integral for a uniform random
order is the same as for the displayed order by symmetry
in $u$. For the sum over lists one gets a further
$(m-1)!$. Since $|v|^{2m} P_{\sigma,a}(v)=q_m(\sigma,a,v)$,
this proves \eqref{eq:tested}. The remaining assertion
of Theorem~\ref{thm:tested} was proved with
\eqref{eq:global}.

For the constant test, the geometric integral with the
factor for starts is
\begin{equation}\label{eq:gram}
 \frac1{(m-1)!}\int_{\disk^{m-1}}
             \left|\det(u_i^j)_{1\le i,j<m}\right|^2
                            \prod_i\area(u_i)
       =\prod_{j=1}^{m-1}\frac{\pi}{j+1}
       =\frac{\pi^{m-1}}{m!}.
\end{equation}
Expand the two determinants. Angular integration forces
the two permutations to agree, and
$\int_\disk |u|^{2j}\area(u)=\pi/(j+1)$.
The remaining integral in $\sigma,v$ is exactly $M_m(a)$
by \eqref{eq:q}. This proves \eqref{eq:asymp} and the
corresponding formula for lists. The upper bounds and
assertions on the constants were established in
Sections~\ref{sec:cost}, \ref{sec:density}
and~\ref{sec:remote}. On a compact annulus $M_m$ has
positive minimum. Dividing the formula with the test
by that for one gives the asserted conditional errors.
The main term after division is the independent product
law \eqref{eq:polylaw}--\eqref{eq:detlaw} with $V$
also recorded.

To pass to each bounded continuous test, take any
sequence of targets converging within the annulus.
The proposed laws converge to the one for the limit
target by the density bounds and continuity in
Section~\ref{sec:density}. By the preceding estimates
the observed laws have the same limit on bounded
Lipschitz tests, since $\mathcal E_m(h)=o(h^{d_m})$
under \eqref{eq:res}. This implies weak convergence.
For instance approximate the indicator of a closed
set from above by $\max(0,1-n\dist(\cdot,E_0))$, with
$E_0$ the set, and then let $n$ increase. This gives
the closed-set criterion. Compactness of the annulus
now gives uniformity for each bounded continuous test.
The same argument on the torus needs only $h\to0$.
This completes Theorem~\ref{thm:local} and
Corollary~\ref{cor:lists}.

For a symmetric test of the squared radii the same
expansion leaves identical integrals for every diagonal
pair of permutations. With $t=|u|^2$ this gives independent
densities $(j+1)t^j$ after forgetting the order.
Equivalently this is the radial calculation in
\cite[Theorem~26]{HKPV} for normalized monomials on the
unit disc, with eigenvalue zero for the constant and one
in degrees $1,\ldots,m-1$. The largest squared radius
has distribution function
$\prod_{j=1}^{m-1}t^{j+1}=t^{d_m/2}$. In particular
for pairs the displacement is rotationally invariant
and its modulus has distribution function $t^4$.

\section{Critical points and nearby values}\label{sec:critical}

Let $a$ range over a compact annulus and use the sampling
of Theorem~\ref{thm:local}, including its assumptions on
$h$. Write
\[
                     Q(Z)=V Z\prod_{j=1}^{m-1}(Z-U_j).
\]
The derivative of \eqref{eq:rescale} is
$F'(z+hZ)/(a h^{m-1})$. Its law on every fixed disc
follows by Cauchy's integral formula applied on a larger
disc, jointly with the other variables of the theorem.

Almost surely $V\ne0$, by the density in \eqref{eq:q},
and the roots of $Q'$ are simple. The
discriminant condition for a multiple root of the
derivative is a polynomial condition on the $U_j$ and
is nontrivial, as one sees by taking distinct positive
real $U_j$ and using interlacing. For $m=2$ the derivative
is linear. By the Gauss--Lucas theorem all the roots of
$Q'$ lie strictly inside the unit disc, since the roots
of $Q$ do. Consequently with probability tending to one
the original disc contains exactly $m-1$ critical points,
all simple. Their displacements in units of $h$, with
the values there centred at $a$ and divided by $a h^m$,
converge in law to the unordered collection
\begin{equation}\label{eq:crit}
                       \{(\xi,Q(\xi)):Q'(\xi)=0\}.
\end{equation}
Here and in the next assertion compare to the law for
the current $a$ as in Theorem~\ref{thm:local}. Indeed,
along any convergent sequence in the annulus the limiting
laws in \eqref{eq:polylaw} converge by the continuity
and decay of the densities. The maps giving these finite
collections are continuous almost surely by Rouch\'e's
theorem on small disjoint discs and on the boundary.
One may use any convention on the event of a wrong count.

For pairs the collection in \eqref{eq:crit} is
\[
                       (U_1/2,-V U_1^2/4).
\]
By joint convergence the critical point differs from
the actual midpoint by $o(h)$ in probability. The ratio
of \eqref{eq:asymp} for $m=2$ to \eqref{eq:count} gives
the probability in Theorem~\ref{thm:pair}, with constant
\eqref{eq:constant}. The density in \eqref{eq:detlaw}
becomes $2|u|^2/\pi$. This proves all the claims of the
opening example and theorem, including the probability
$1/16$ upon halving the radius.

More generally for any fixed finite set of $\theta\in\C$
one can jointly record the solutions in $Z$ of
\begin{equation}\label{eq:shift}
                      F(z+hZ)=a(1+h^m\theta)
\end{equation}
on each fixed disc $|Z|\le C$, $C>0$. The limiting
collections are the roots of $Q(Z)=\theta$ there, all
using the same $Q$. For $\theta=0$ simplicity and the
absence of roots on the boundary follow from
\eqref{eq:detlaw}. For $\theta\ne0$ fix the neighbours
and write $Q=V Q_0$ with $Q_0$ monic. A multiple root
would force $V$ to take one of finitely many values.
A boundary root forces $V$ into the image of the circle
under $\theta/Q_0$, excluding its poles. This has area
zero by a countable covering by smooth arcs. The law
of $V$ has a density independently of the neighbours.
Thus the same continuity argument applies. This gives
joint information at fixed nearby levels, without a
claim of uniformity over choices made after seeing the
critical values.

\section{Comparing the numbers of neighbours to higher order}
\label{sec:higher}

We turn to Theorem~\ref{thm:expansion}. In this section
$N$ denotes a fixed positive integer, the desired order
of accuracy in $h$. Write
\[
          \mathcal R_m(h)=
             \frac{r h^{d_m-m}}R+
                \frac1R\sum_{j=1}^{m-1}r^{2(m-j)}h^{d_j}.
\]
For $\omega$ as in \eqref{eq:weight} we will show that
\begin{equation}\label{eq:high}
          T_\omega(h,a)/Y-T_\omega^*(h,a)
                   \ll_{m,p,N} h^{d_m+N}+\mathcal R_m(h).
\end{equation}
The estimate concerns a weight on the count alone.
The gain comes from keeping higher Taylor coefficients
and using only two kinds of boundary events.

Use Lemma~\ref{lem:good} with $q=p$. On each cell the
absolute sum of the weights is bounded by a constant
times $1+\sup_a K_t(a)^p$, since each starting index
has at most $K_t(a)-1$ neighbours. On a good cell or on
the torus it costs $O(W^p)$ and requires $m$ solutions
near a start. Thus the site and grid estimates of
Section~\ref{sec:cost} apply with this power as well.
They prove \eqref{eq:high} when $h<r$ or when $h$ is
bounded below. At $a=0$ the bad cell estimate suffices.
For a half-strip cut at $B_0+4$ for all targets. When
the progression of Section~\ref{sec:remote} exists,
no point beyond $B_0$ has a neighbour. Otherwise there
is no point beyond the cut.

\subsection{A polynomial with more roots than required}
Take $h\ge r$ small. To avoid a loss of order $h$ we use
centres with
\begin{equation}\label{eq:cover}
        s-h\le\sigma\le s+b+h
\end{equation}
in the bounded strip and impose the strip restriction on
the starts in the local count. Use the same centres in
height as in Section~\ref{sec:taylor}. For
$D=m+N-1$ use the Taylor coefficients $c_i$ in
\eqref{eq:coeff} up to order $m$ and the unscaled
$c_i=J^{(i)}(\sigma)/i!$ through order $D$ thereafter.
The polynomial for the normalized logarithm is now
\begin{equation}\label{eq:polyhigh}
       Q_{h,c}(Z)=\sum_{i<m}c_i Z^i
                     +\sum_{i=m}^D h^{i-m}c_i Z^i .
\end{equation}
The corresponding local rule $S_\omega(c)$ counts its
roots $w$ with
\begin{equation}\label{eq:permitted}
             |w|\le1,\qquad s\le\sigma+h\Re w\le s+b ,
\end{equation}
weighted by $\omega$ of the number of other indices
in $|Z-w|\le1$. Use zero for the zero polynomial.
The rule includes multiplicities, and is bounded in
terms of $D,p$. Whenever it has a contribution,
\begin{equation}\label{eq:highsupport}
                   |c|\ll_D\sum_{i=m}^D |c_i|.
\end{equation}
Indeed $m$ roots lie in $|Z|\le2$. The sum of degrees
below $m$ in \eqref{eq:polyhigh} interpolates the negative
of the second sum at these $m$ roots, with multiplicities.
Apply the integral \eqref{eq:interpolate} to this
interpolation problem.

\subsection{Moving only the count}
At a centre where $h^m\ge r_\sigma$, put
\[
                    \tau=\max(h^N,r_\sigma/h^m).
\]
On the torus alone again omit the resolution restriction
and take $\tau=h^N$. Let $S_{h,\omega}$ be the actual
weighted sum in the centre window with \eqref{eq:permitted}
on the scaled starting positions. We claim
\begin{equation}\label{eq:highmove}
 \left\langle\left|S_{h,\omega}
       -\sum_{\lambda\in\cL_a} S_\omega(c+\tau y)
                           \right|\right\rangle
                   \ll (1+|y|)^{C_1}\tau h^{D_m}
\end{equation}
for $y\in\C^{D+1}$, with the mean convention of
Lemma~\ref{lem:move}. We give the changes in its proof.

Use $M\le W<2M$, $H=1+|y|$, $T=M+H$ as there.
By \eqref{eq:highsupport} the perturbed rule has at
most $O(T)$ possible lifts. The range of $hT$ above
a small constant is absorbed by moments as before,
now inserting $1\ll(hT)^{D_m+N}$. Otherwise, by
\eqref{eq:highsupport} and the division argument of
Section~\ref{sec:cost}, any contribution on either side
gives a unique relevant lift with $|c|\ll T$.
On $|Z|\le4$ the analytic function
\[
                   \frac{g_t(\sigma+hZ)-\lambda}{h^m}
\]
differs from $Q_{h,c}$ by $O(Mh^N)$, by Taylor's
formula and $L^{-B_1}/h^m\le h^N$. Use $g$ for the
actual function on the torus. Throughout the disc
the lifted logarithm stays within $O(h^m T)$ of
$\lambda$ before division. Thus only this lift can
give a solution. We can work with the logarithm itself,
without expanding the exponential.

Join the analytic function to $Q_{h,c+\tau y}$ by
a straight segment of holomorphic functions. Every
intermediate function differs from $Q_{h,c}$ by
$O(\tau T)$ on $|Z|\le4$. The count can change only
in the following events.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A root is on the boundary in \eqref{eq:permitted},
on the unit circle or on one of the two vertical segments.
\item Two roots in $|Z|\le2$ are at distance one.
\end{enumerate}
In fact, at any parameter with neither event, choose
a radius between two and three with root-free circle.
Isolate the distinct roots inside in small discs. The
starting and neighbour decisions for all relevant indices
are constant in the discs, including for indices sharing
one disc. Rouch\'e's theorem preserves the numbers in
the discs and the total inside the chosen radius.
Any roots further away cannot be neighbours. An identically
zero intermediate function already gives event (i).

Both events have small covers in the original coefficient
space, of real dimension $n=2D+2$. For (i) choose a
point on an arc or segment of bounded length and all
coefficients except $c_0$. Solve for $c_0$ to impose
the zero there. The required correction to $Q_{h,c}$
is $O(\tau T)$. For (ii) choose $w$ in the disc and a
direction $e$ on the unit circle, giving $w'=w+e$.
Retain all coefficients from degree two onwards and
solve for $c_0,c_1$ to impose both zeros. Since $m\ge2$
these coefficients enter with no power of $h$. The
determinant of the two equations has modulus one, so
the correction again costs $O(\tau T)$. In the two cases
there are respectively $1+2D$ and $3+2(D-1)$ real
parameters, both equal to $n-1$. On the boxes of size
$O(T)$ the parametrizations have Lipschitz constants
bounded by a polynomial in $T$, uniformly even when a
vertical segment is very short. Taking parameter grids
of mesh $\tau$ and enlarging for the corrections gives
$O(T^{C_2}\tau^{1-n})$ cubes of side $\tau$.

In physical coordinates these cubes have widths
comparable to $\tau h^{(m-i)_+}$ in component $i$.
They satisfy
\[
             \tau h^{(m-i)_+}\ge r_\sigma R^i
                              \quad(0\le i\le D)
\]
for large $Y$. If $h^m\le R^{-D}$ then $hR\le1$ and
the claim follows from the second term in $\tau$.
Otherwise $h^{m+N}$ exceeds $r_\sigma R^D$ eventually,
since $r_\sigma\le L^{-(s-h_0)}$. The volume factor from
$h$ is still $h^{D_m}$. Applying Lemma~\ref{lem:box} with
the weight for the actual count and for dyadic summation
now gives \eqref{eq:highmove}, just as in \eqref{eq:cross}.

\subsection{Comparison and the remaining integral}
Average $y$ with the same type of density as in
Section~\ref{sec:limit}. By \eqref{eq:highsupport},
cutting $S_\omega$ at $|c|\le L$ before convolution and
restoring discarded cells in the smoothed test again
costs an arbitrarily small fixed power of $L^{-1}$.
The frequency support just checked and \eqref{eq:period}
give comparison at the centre with error $O(\tau h^{D_m})$
using \eqref{eq:highmove} on both spaces. The bad actual
sums have cost $O(L^{-B_1})$ with $B_1$ as large as needed.

Integrate over \eqref{eq:cover} and divide by $\pi h^2$.
Every admitted start now has exactly this coverage
in the centre plane, with the same negligible end loss
in height. If $h\le1/R$, then $r_\sigma\le\e r$ in
\eqref{eq:cover}. Its positive powers integrate with
the same $1/R$ saving as before. For $h^m<r_\sigma$
use the site bound at $h$ as in Section~\ref{sec:limit},
permitting $h\ge r_\sigma/\e$ by enlarging the first
box width by a fixed factor. These sites contribute
$O(\mathcal R_m(h))$ after division by area. For
$h>1/R$ every centre is resolved and $r_\sigma/h^m$
is smaller than $h^N$. This proves \eqref{eq:high}.

For the full product alone we can use \eqref{eq:highmove}
with $y=0$, $J$ replaced by $g$ and $\tau=h^N$.
As in Section~\ref{sec:limit}, changing variables in
the density of the Taylor coefficients gives
\begin{align}
 T_\omega^*(h,a)
    &=\frac{h^{d_m}}\pi
       \int_{s-h}^{s+b+h}\int_{\C^{D+1}} S_\omega(c)
             \sum_{\lambda\in\cL_a}
                   p_{\sigma,D}(X_\lambda(h,c))
                    \prod_{i=0}^{D}\area(c_i)\dd\sigma
                           +O(h^{d_m+N}),                 \label{eq:raw}\\
 X_\lambda(h,c)
    &=(\lambda+h^m c_0,h^{m-1}c_1,\ldots,hc_{m-1},
                                             c_m,\ldots,c_D).\notag
\end{align}
The integral is absolutely convergent and uniformly
bounded by \eqref{eq:highsupport} and the density bounds.
We next remove the root count from this integral.

\section{An even integral for ordered lists}\label{sec:expansionproof}

Take first $\omega(n)=(m-1)!\binom n{m-1}$. With the
convention of Section~\ref{sec:higher} let $N=2K+2$
and $D=m+N-1$. For the integral \eqref{eq:raw} we must
choose $m$ roots of a polynomial of degree $D$. Only
the chosen roots are constrained. We leave the others
in the form of coefficients. A related formula for
polynomials with independent real coefficients having
densities appears in G\"otze, Koleda and Zaporozhets
\cite[(3) and Theorem~2.1]{GotzeKZ}. They integrate
over a polynomial quotient for mixed real and complex
correlations. Here the coefficients have a joint complex
density. Keeping the original high coefficients will
let us differentiate at $h=0$.

\subsection{Changing just the lower coefficients}
Fix the high coefficients $y=(c_m,\ldots,c_D)$ and
ordered positions $w=(w_1,\ldots,w_m)$. Define
$P(Z)=\prod_{i=1}^m(Z-w_i)$ and divide
\begin{equation}\label{eq:division}
       \sum_{i=m}^D h^{i-m}c_i Z^i
                   =P(Z)B(Z)-\sum_{i<m}c_i Z^i .
\end{equation}
This determines the quotient $B$ and all lower
coefficients uniquely, so that $Q_{h,c}=PB$.
The coefficients so obtained are polynomial in $h,w,y$
and linear in $y$, by division by the monic polynomial
$P$. In particular there is no loss near a repeated
root.

For $h>0$ and distinct $w_i$, differentiation at fixed
$y$ gives as in Section~\ref{sec:jacobian} the real
Jacobian of the map to the lower coefficients,
\begin{equation}\label{eq:highjac}
      \frac{\prod_i |Q_{h,c}'(w_i)|^2}{|\Delta(w)|^2}
                    =|\Delta(w)|^2\prod_i|B(w_i)|^2 .
\end{equation}
There is no factorial divisor in this formula for the
count. Indeed almost every coefficient vector gives a
polynomial of degree $D$ with simple roots. Over such
a vector the preimages are exactly the ordered choices
of $m$ different roots. Use the ordinary change of
variables on local inverse charts with multiplicity.
For instance partition a countable cover by injective
charts into disjoint Borel pieces and sum their integrals.
The remaining set in the parameters where the Jacobian
vanishes contributes zero, and the set of repeated
$w_i$ is null. This implements precisely the sum over
lists, including the choice of first index.

\subsection{A fixed domain}
Write $w_{i+1}=w_1+u_i$ for $1\le i<m$. Take $x$
to be the actual abscissa of the start, so
$\sigma=x-h\Re w_1$. By \eqref{eq:cover} and
\eqref{eq:permitted} the domain in these variables is
\[
        s\le x\le s+b,\quad w_1\in\disk,\quad
         u\in\disk^{m-1},\quad y\in\C^{D-m+1},
\]
up to null boundaries. As before use the fixed bounded
cut for a half-strip. Denote ordinary product measure
on this domain by $\dd\mu=\dd x\area(w_1)\area(u)\area(y)$,
where on vectors $dA$ denotes product area. Put
\begin{align}
 I_{m,D}(h,a)
   &=\frac1\pi\int |\Delta(0,u)|^2\prod_{i=1}^m|B(w_i)|^2
     \sum_{\lambda\in\cL_a}
      p_{x-h\Re w_1,D}(X_\lambda(h,c))\dd\mu ,\label{eq:integral}\\
 b_{m,k}(a)
   &=\frac{1}{(2k)!}\,\partial_h^{2k}I_{m,D}(0,a)
                           \qquad (0\le k\le K).        \label{eq:even}
\end{align}
Here $c$ is determined by $w,y,h$ in \eqref{eq:division}.
The first line defines a function also for real $h$
near zero of either sign.

All derivatives in $h$ through order $N$ may be taken
under the integral, uniformly in $a$. Indeed the
derivatives of the polynomials in \eqref{eq:division}
are bounded by fixed powers of $1+|y|$ on this domain.
In the density the last $D-m+1$ coordinates remain $y$.
Thus Lemma~\ref{lem:block}, including derivatives in
the abscissa, gives an integrable majorant of arbitrary
polynomial decay in $y$ even after summing the lifts.
This also gives boundedness and continuity of the
coefficients in $a$. Use local logarithms at finite nonzero
targets. At $a\to0$ or $|a|\to\infty$ the sum tends
to zero pointwise in the integration variables since
the lifts escape in real part.

The integral is even in $h$. Replace $h$ by $-h$ and
all the $w_i$ by $-w_i$, keeping $x,y$ fixed. The
polynomial $Q_{h,c}(Z)$ becomes $(-1)^m Q_{h,c}(-Z)$.
Thus $B(Z)$ becomes $B(-Z)$ and the lower coefficients
become $(-1)^{m-i}c_i$. Both $X_\lambda(h,c)$ and
$x-h\Re w_1$ are unchanged. The domain and the other
factors are invariant.

It follows from \eqref{eq:raw}--\eqref{eq:integral}
and Taylor's formula that the expected ordered count in
unit height is
\begin{equation}\label{eq:ordseries}
        h^{d_m}\sum_{k=0}^K b_{m,k}(a)h^{2k}
                              +O(h^{d_m+2K+2}).
\end{equation}
Uniqueness of asymptotic coefficients shows that
\eqref{eq:even} is independent of the choice of $K\ge k$.
At $h=0$ we have $B=c_m$, the argument of the density
is $(\lambda,0,\ldots,0,y)$, and the $w_1$ integral
cancels $1/\pi$. Integrating out the coefficients above
order $m$ gives $p_{x,m}$. Now \eqref{eq:gram} without
the factor $1/(m-1)!$ proves \eqref{eq:b0}.

\section{Centring the group at its mean}\label{sec:slope}

We prove Proposition~\ref{prop:slope}. In
\eqref{eq:integral} the integration in $w_1$ comes
from the freedom to choose the centre of the window.
Using this freedom we can remove the terms linear in
$h$ from the polynomial data. The second-order term
will then come from translating the abscissa.

\subsection{Another window for the same lists}
Work on the torus and count ordered lists. Put
\[
             \mu_u=\frac1m\sum_{j=1}^{m-1}u_j .
\]
In the local rule replace $|w_1|\le1$ by
$|w_1+\mu_u|\le\delta$ for a fixed $0<\delta\le1/4$.
Keep the actual strip restriction on $w_1$ in
\eqref{eq:permitted}. Thus the centre ranges over the
disc of radius $\delta h$ about the mean of the selected
positions. Use centres up to $2h$ beyond each edge.
Every list has coverage $\pi\delta^2 h^2$ and its scaled
positions have modulus at most $2+\delta$.

We justify \eqref{eq:raw} with this new rule and the
new area factor. Use the proof of \eqref{eq:highmove}
with $g$ and $\tau=h^N$, without an auxiliary perturbation.
Work on a fixed enlargement, which is available for
small $h$ on the torus. The support and Taylor estimates
are unchanged with the larger radius $2+\delta$. The
boundary events for an edge of the strip or a pair at
distance one have the same covers as before, now in a
disc of radius three. The additional possibility is a
list at
\begin{equation}\label{eq:centroid}
                         |w_1+\mu_u|=\delta.
\end{equation}
Indeed with no such boundary event the local count of
lists is constant along the path. Isolating each distinct
position in a small disc preserves the number of ordered
choices of indices from those discs, including when
several indices come from one disc. For a list to enter
or leave the test, at some parameter it must satisfy
the closed constraints with an equality.

At \eqref{eq:centroid} the intermediate analytic function
has the selected $m$ zeros with multiplicities and differs
from \eqref{eq:polyhigh} by $O(h^N M)$ on $|Z|\le4$.
Interpolate the difference by \eqref{eq:interpolate}.
This moves just the lower $m$ coefficients by $O(h^N M)$
and imposes the chosen zeros on the polynomial. The
resulting coefficient vectors come from the variables
\[
     u\in\disk^{m-1},\qquad w_1+\mu_u=\delta\e^{\ii\theta},
                    \qquad c_m,\ldots,c_D ,
\]
allowing the closed discs. By \eqref{eq:division} the
map to coefficients is Lipschitz with polynomial cost
in $M$. There are $2(m-1)+1+2(D-m+1)=2D+1$ real
parameters. The same cube estimate as in
Section~\ref{sec:higher} proves the required bound
for this event. This proves the new integral formula
with remainder $O_\delta(h^{d_m+N})$.

It follows that in \eqref{eq:integral} one can replace
the average in $w_1$ on the unit disc by the average on
$|w_1+\mu_u|\le\delta$ for purposes of computing the
coefficients \eqref{eq:even}. Indeed for each fixed
$\delta$ the even expansion is for the same ordered
count. By uniqueness its coefficients agree. Now send
$\delta$ to zero in the coefficients, using the integrable
derivative bounds of Section~\ref{sec:expansionproof}.
No uniformity in the remainder as $\delta\to0$ is needed.
We may therefore set
\begin{equation}\label{eq:meanroots}
              w_1=-\mu_u,\qquad w_{i+1}=u_i-\mu_u
\end{equation}
and omit the average in $w_1$.

\subsection{Rotation removes the quadratic terms at fixed abscissa}
In \eqref{eq:meanroots} the sum of the $m$ roots of $P$
is zero. Write $v=c_m$ and $t=c_{m+1}$ in this calculation.
The quotient of $Z^{m+1}$ by $P$ is $Z$, since the
coefficient of $Z^{m-1}$ in $P$ vanishes. Hence
\[
       B(Z)=v+htZ+O(h^2),\qquad
       \prod_i B(w_i)=v^m+O(h^2).
\]
Also $c_{m-1}=0$ at $h=0$, so that
$X_\lambda(h,c)=(\lambda,0,\ldots,0,y)+O(h^2)$.
Here the expansions are for fixed integration variables.

In both the product of the quotient values and the
unscaled jet, the terms in $h^2$ are holomorphic
homogeneous polynomials of degree two in the roots.
To verify this, divide each $Z^{m+j}$ separately by $P$.
Scaling $Z$ and all roots together shows that the quotient
evaluated at a root has degree $j$ in the roots, and
the coefficient of degree $i<m$ of the remainder has
degree $m+j-i$. These are precisely the powers of $h$
after the scaling in \eqref{eq:polyhigh} and
\eqref{eq:raw}. Simultaneous rotation of all the $u_i$
thus makes the second-order contribution at fixed
abscissa integrate to zero, since the linear terms
vanish. For the real density and the squared modulus
this argument applies to the homogeneous terms and
their conjugates separately.

Only the evaluation at $x+h\Re\mu_u$ remains.
The coefficient at order two is
$\frac12(\Re\mu_u)^2\partial_x^2$ applied to the
density at the limiting jet. Averaging over rotations
replaces the factor by $|\mu_u|^2/4$. To evaluate the
geometric integral multiply the determinant in
\eqref{eq:gram} by $\sum_i u_i$. This raises the last
exponent from $m-1$ to $m$. Indeed, in the determinant
expansion the multiplication gives a sum of determinants
with one exponent raised by one. Every other choice
duplicates a column. Orthogonality of monomials therefore
multiplies the squared norm by $m/(m+1)$. Thus
\[
    \int_{\disk^{m-1}} |\Delta(0,u)|^2
                  \frac{|\mu_u|^2}4\area(u)
       =\frac{1}{4m^2}\frac{m}{m+1}\frac{\pi^{m-1}}m .
\]
Marginalizing the higher coefficients gives
$\int_s^{s+b}\partial_x^2 I_m(x,a)\dd x$ as the other
factor. This proves \eqref{eq:b1}, since $I_m$ vanishes
identically far to the right. For starts, $d_{m+1}$
exceeds $d_m+2$, so only the coefficient at rank $m$
will contribute in \eqref{eq:series}.

\section{From lists to a weight on the number of neighbours}
\label{sec:weights}

Return to an arbitrary $\omega$ in \eqref{eq:weight}.
Choose an integer $J\ge\max(p,m)$ so large that
$d_{J+1}\ge d_m+2K+2$. For every nonnegative integer $n$,
\begin{equation}\label{eq:newton}
      \omega(n)=\sum_{j=1}^J
          \Delta_+^{\,j-1}\omega(0)\binom n{j-1}
                          +O_{J,p}\left(\binom nJ\right).
\end{equation}
For $n<J$ this is exact, by expanding the $n$-th power
of the shift operator $1+\Delta_+$. For $n\ge J$ the
weight and the truncated sum are bounded by a constant
times $(1+n)^{J-1}$, which suffices. The coefficients
in the sum vanish for $j<m$.

Apply this formula to the full random product.
The term $\binom{n_z}{j-1}$ counts the lists at $z$
divided by $(j-1)!$. The mean contribution of the
remainder is $O(h^{d_{J+1}})$ by the bound for lists
on the torus. Use \eqref{eq:ordseries} for each retained
order and keep the powers through $d_m+2K$. All
$d_j$ are even. Thus the discarded powers are
$O(h^{d_m+2K+2})$. This proves \eqref{eq:series} for
$T_\omega^*$. Using \eqref{eq:high} at $N=2K+2$ proves
Theorem~\ref{thm:expansion}.

For instance, for any $l\ge2$ take
\[
                 \omega(n)=\binom n{l-1}-\one_{n\ge l-1}.
\]
The first nonzero value is $\omega(l)=l-1$. Consequently
\begin{align}
 \frac1Y\left(\frac{N_l^{\rm ord}(h,a)}{(l-1)!}
                          -N_l(h,a)\right)
   &=(l-1)\frac{\pi^l}{(l+1)!}M_{l+1}(a)h^{d_{l+1}}
                                                        \notag\\
   &\quad+O_l(h^{d_{l+1}+2}+\mathcal R_{l+1}(h)).
                                                  \label{eq:excess}
\end{align}
Here $m=l+1$, but $p=l$ suffices, since only growth
of the weight matters in an exceptional cell.
For the torus the error is $O_l(h^{d_{l+1}+2})$.
The first term gives a relative asymptotic on compact
annuli in height as soon as $h\to0$ with
$h^{l+1}\sqrt R/r\to\infty$, by the argument after
\eqref{eq:edge}. This proves Corollary~\ref{cor:surplus}
when $l=2$. Applying the comparison at the first
nonzero value of the difference of the weights is
essential here. Subtracting two estimates with errors
at order $l$ would lose the precision in
\eqref{eq:excess}.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, searched
the literature, wrote and reviewed the manuscript, and
prepared the sources. Lean 4.36.0 with Mathlib checked
finite product and exponent
identities for the grid estimate, and projection and
convex hull inequalities in the example of slow
convergence. It also checked the selection between two
adjacent moment orders and numerical inequalities for the
height condition on lists. Further checks in Lean cover
the finite difference formula for the weights, a uniform
bound for its remainder and the first coefficient for
the surplus. Exact examples tested the coefficient
Jacobians, radial moments and the formula for the first
correction in a Gaussian model. Other calculations
tested the expansion at the escaping points.
The proofs of the analytic estimates, counts and
limiting laws are given in the text and have not been
formalized. No part of this manuscript has been
verified by a human reader.

\phantomsection


\addcontentsline{toc}{section}{References}\begin{thebibliography}{99}
\small
\bibitem{AlpogeRH} L. Alp\"oge,
\href{https://alpo.ge/remark.pdf}{Announcement concerning the
Riemann hypothesis}, November 2026, p.~1.

\bibitem{AnconaLet} M. Ancona and T. Letendre,
\emph{Multijet bundles and application to the finiteness of moments
for zeros of Gaussian fields}, Anal. PDE \textbf{18} (2025), 1433--1476.
\doi{10.2140/apde.2025.18.1433}. Locators refer to \arxiv{2307.10659v2}.

\bibitem{BalGon} S. Baluyot and S. M. Gonek,
\emph{Explicit formulae and discrepancy estimates for $a$-points
of the Riemann zeta-function}, Pacific J. Math. \textbf{303} (2019), 47--71.
\doi{10.2140/pjm.2019.303.47}.

\bibitem{BorJes} V. Borchsenius and B. Jessen,
\emph{Mean motions and values of the Riemann zeta function},
Acta Math. \textbf{80} (1948), 97--166.
\doi{10.1007/BF02393647}.

\bibitem{BouWatt} J. Bourgain and N. Watt,
\emph{Decoupling for perturbed cones and the mean square of
$|\zeta(\frac12+\mathrm it)|$}, Int. Math. Res. Not. IMRN
(2018), 5219--5296. \doi{10.1093/imrn/rnx009}.
Locators refer to \arxiv{1505.04161v1}.

\bibitem{CrimFR} J. Crim, W. Frendreiss and A. Roy,
\emph{Global behavior of the value distributions of Riemann
zeta-function approximations}, J. Math. Anal. Appl.
\textbf{546} (2025), article 129187.
\doi{10.1016/j.jmaa.2024.129187}.

\bibitem{FengYao} R. Feng and D. Yao,
\emph{Smallest distances between zeros of Gaussian analytic functions},
Adv. Math. \textbf{496} (2026), article 110999.
\doi{10.1016/j.aim.2026.110999}. Locators refer to \arxiv{2604.26316v1}.

\bibitem{GonLesMil} S. M. Gonek, S. J. Lester and M. B. Milinovich,
\emph{A note on simple $a$-points of $L$-functions},
Proc. Amer. Math. Soc. \textbf{140} (2012), 4097--4103.
\doi{10.1090/S0002-9939-2012-11275-4}.

\bibitem{GotzeKZ} F. G\"otze, D. Koleda and D. Zaporozhets,
\emph{Correlations between real and complex zeros of a random
polynomial}, \arxiv{1610.03610v1}.

\bibitem{HaimiOR} A. Haimi, L. Odelius and J. L. Romero,
\emph{Local repulsion between zeros and critical points of the
Gaussian Entire Function}, \arxiv{2510.06821v2}.

\bibitem{LamLR} Y. Lamzouri, S. Lester and M. Radziwi\l\l,
\emph{Discrepancy bounds for the distribution of the Riemann
zeta-function and applications}, J. Anal. Math.
\textbf{139} (2019), 453--494.
\doi{10.1007/s11854-019-0063-1}. Locators refer to \arxiv{1402.6682v1}.

\bibitem{MichYak} M. Michelen and O. Yakir,
\emph{Fluctuations in the logarithmic energy for zeros of random
polynomials on the sphere}, Probab. Theory Related Fields
\textbf{191} (2025), 569--626. \doi{10.1007/s00440-024-01334-9}.
Locators refer to \arxiv{2304.02898v2}.

\bibitem{Nagoshi} H. Nagoshi, \emph{Simultaneous universality
and simple $a$-points of the Riemann zeta-function and its derivatives},
Axioms \textbf{15} (2026), article 712.
\doi{10.3390/axioms15100712}.

\bibitem{NagoshiFam} H. Nagoshi,
\emph{On universality and simple $a$-points of a family of Dirichlet
$L$-functions and their derivatives}, J. Math. Stat. Stud.
\textbf{7} (2026), no.~6, 16--23.
\doi{10.32996/jmss.2026.7.6.3}.

\bibitem{NazSod} F. Nazarov and M. Sodin,
\emph{Correlation functions for random complex zeroes. Strong
clustering and local universality}, Comm. Math. Phys.
\textbf{310} (2012), 75--98.
\doi{10.1007/s00220-011-1397-4}. Locators refer to \arxiv{1005.4113v1}.

\bibitem{PoulyMax} B. Pouly,
\emph{Zeros and prescribed values of zeta sums in vertical intervals},
Zenodo (2026). \doi{10.5281/zenodo.25236867}.

\bibitem{RoyWai} A. Roy and S. Wainaina,
\emph{$a$-points of partial sums of the Riemann zeta function},
J. Math. Sci. \textbf{270} (2023), 803--814.
\doi{10.1007/s10958-023-06391-4}.

\bibitem{RoyYou} A. Roy and K. You,
\emph{Non-zero values of a family of approximations of a class
of $L$-functions}, \arxiv{2411.08364v2}.

\bibitem{Wongkew} R. Wongkew,
\emph{Volumes of tubular neighbourhoods of real algebraic varieties},
Pacific J. Math. \textbf{159} (1993), 177--184.
\doi{10.2140/pjm.1993.159.177}.

\bibitem{HKPV} J. B. Hough, M. Krishnapur, Y. Peres and B. Vir\'ag,
\emph{Determinantal processes and independence},
Probab. Surv. \textbf{3} (2006), 206--229.
\doi{10.1214/154957806000000078}. Locators refer to \arxiv{math/0503110v2}.
\end{thebibliography}
\end{document}